\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,tikz}
\usepackage[unicode,breaklinks,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Mingchang Liu}
\date{}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\ }
\DeclareMathOperator{\SL}{SL}
\title[Foulkes inequalities at gap two]{A Foulkes inequality for two-column tails at gap two}
\subjclass[2020]{Primary 05E05, 20G05}
\keywords{Plethysm, Foulkes' conjecture, binary forms, Gaussian binomial coefficients}
\hypersetup{bookmarksdepth=2,pdftitle={A Foulkes inequality for two-column tails at gap two},pdfauthor={Mingchang Liu}}
\begin{document}
\begin{abstract}
We compare the multiplicities of a Schur function in $h_a[h_{a+2}]$
and $h_{a+2}[h_a]$ when the third part of its index is at most two.
The Foulkes inequality holds for $a\ge10^{12}$. For every $a$ it also holds
if the first two parts differ by at least $a-1$, if at least
400 further rows have length two, or if at most $a-400$ rows follow
the first two. Fourier inversion compares two reflected multiplicities
of a binary character. A separate injection lowers the threshold to
$160\,394$ when an odd number of rows below the first two have length one.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:binary}
Let $h_d$ be the complete symmetric function of degree $d$, and let
$s_\lambda$ be the Schur function indexed by $\lambda$.
For positive integers $a,b$ and $\lambda\vdash ab$, put
\[
 m_{a,b}(\lambda)=[s_\lambda]h_a[h_b],\qquad
 c_{a,b}(\lambda)=m_{b,a}(\lambda)-m_{a,b}(\lambda).
\]
Thus $m_{a,b}(\lambda)$ is the multiplicity of $\mathbf S_\lambda V$
in $\Sym^a(\Sym^b V)$ over $\C$ for $\dim V\ge\ell(\lambda)$.
From now on $a\le b$. We call $\Sym^a(\Sym^b V)$ the source and $\Sym^b(\Sym^a V)$
the target. Foulkes \cite{Foulkes} conjectured that
$c_{a,b}(\lambda)\ge0$. Hermite reciprocity gives equality when
$\lambda$ has at most two rows \cite{FH}.

We allow arbitrarily many rows below the first two, but require
that they fit in two columns. Write
\[
 \lambda=(p,s,\gamma),\qquad
 \gamma=(2^J,1^{X-J}),\quad \gamma'=(X,J),\quad 0\le J\le X.
\]
The column heights $X,J$ of this tail may both grow with $a$.
We append zero parts when convenient and call $b-a$ the gap.
\begin{mainthm}\label{main}
Let $a\ge1$, $b=a+2$ and let
$\lambda=(p,s,2^J,1^{X-J})\vdash ab$ be a partition
with $0\le J\le X$. In particular $p\ge s\ge\gamma_1$,
taking $\gamma_1=0$ for the empty tail. Then
$c_{a,b}(\lambda)\ge0$ if any one of the following holds:
\begin{equation}\label{eq:ranges}
 p-s\ge a-1,\qquad a-X\ge400,\qquad J\ge400,\qquad a\ge10^{12}.
\end{equation}
For $J=0$ there is equality, and the inequality holds for all $X$ when
$J=1$. For $J=2$ it holds for odd $X$.
For $J\ge1$ another sufficient
condition is that $X-J+1$ be even and at least $J(J+1)-2$.
\end{mainthm}

\begin{corollary}\label{cor:odd}
For $\lambda=(p,s,2^J,1^{X-J})\vdash a(a+2)$ with $X-J$ odd,
one has $c_{a,a+2}(\lambda)\ge0$ for $a\ge160\,394$.
\end{corollary}
\begin{proof}
It suffices to consider $1\le J\le399$ and $a-X\le399$.
Then $X-J+1\ge a-797\ge159\,597$. This integer is even, hence
at least $159\,598=399\cdot400-2\ge J(J+1)-2$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\fill[black!16] (0,2) rectangle (4.4,3.4) (2.2,0) rectangle (4.4,2);
\draw[dashed] (2.2,0) -- (2.2,2) -- (0,2);
\draw[->] (0,0) -- (4.8,0) node[right] {$J$};
\draw[->] (0,0) -- (0,3.75) node[above] {$a-X$};
\draw (0,0) -- (0,-.1) node[below] {$1$};
\draw (2.2,0) -- (2.2,-.1) node[below] {$400$};
\draw (0,0) -- (-.1,0) node[left] {$2$};
\draw (0,2) -- (-.1,2) node[left] {$400$};
\node[align=center] at (1.1,1.16) {Transfer for\\odd $X-J$};
\node at (3.3,1.16) {Fourier};
\node at (2.2,2.7) {Fourier};
\draw[thick] (0,0) rectangle (.35,.36);
\draw[densely dotted] (.35,.36) -- (5.9,.5);
\begin{scope}[xshift=6.35cm,yshift=-.42cm,x=.50cm,y=.50cm]
 \fill[black!18] (.6,1.6) rectangle (1.4,7.4);
 \draw[->] (.4,1.4) -- (7,1.4) node[right] {$J$};
 \draw[->] (.4,1.4) -- (.4,7.9) node[above] {$a-X$};
 \foreach \jj in {1,...,6} \node[below] at (\jj,1.4) {$\jj$};
 \foreach \yy in {2,...,7} \node[left] at (.4,\yy) {$\yy$};
 \foreach \jj in {1,...,6} \foreach \yy in {2,...,7} {
  \pgfmathtruncatemacro{\pty}{mod(\jj+\yy,2)}
  \ifnum\pty=1 \fill (\jj,\yy) circle (2.4pt);
  \else\draw[fill=white] (\jj,\yy) circle (2.4pt);\fi}
\end{scope}
\end{tikzpicture}
\caption{Two tests for $160\,394\le a<10^{12}$. The left panel
is schematic. The Fourier bound includes both dashed edges.
The right panel enlarges the boxed corner for even $a$.
Corollary~\ref{cor:odd} covers the filled dots. For odd $a$
exchange filled and open dots. All points in the shaded column
$J=1$ are covered by Section~\ref{sec:hook}. An open dot can
also satisfy $p-s\ge a-1$.}\label{fig:regions}
\end{figure}

Figure~\ref{fig:regions} shows where the two arguments apply.
The inset starts at $a-X=2$ because a nonzero source requires
$X+2\le a$ by Pieri. For example, take an integer $t\ge2$ and let $a=4t^2$, $X=a-2t$, $J=a/2$ and
$p=s=(ab-X-J)/2$. The first two rows then agree, the number
of missing rows $a-2-X$ tends to infinity, and their proportion
tends to zero. The test $J\ge400$ applies from $t=15$ onwards.
The cutoff in the fourth test comes from unoptimized bounds for
Gaussian binomials with bounded sample sizes.

\topic{Earlier comparisons}
Brion's comparison \cite{Brion} fixes $a$ and takes $b$
sufficiently large. Peng's fixed-dimension theorem \cite{Peng} keeps the number of rows
bounded. For the present family the unsigned drafts in
\texttt{Vandamnson/foulkes-research-results}, in particular
\cite{Adjacent,Shifted}, give a comparison at gap one and a character
formula at every gap. In particular \cite[eqs.~(4), (7)]{Shifted}
gives nonnegative weight multiplicities for the virtual character of
$\SL_2$ acting on the first two letters. The question here concerns
the \emph{first differences} of those multiplicities. For example, $2x^2+1+2x^{-2}$ has positive coefficients on its
support but multiplicity $1-2=-1$ at the trivial representation.
Equations~(2)--(3) of \cite{Shifted} also give individual
inequalities under lower bounds on $p-s+1$. The proposed
asymptotic estimates in \cite{Bridge,Dense,HeightBinary} cover, respectively,
a linear lower bound on $b-X$ at bounded ratio, fixed $a-X$ at
fixed gap, and a range with $J\sqrt{\min(a,b-X-1+J)}\le\epsilon a$
for small $\epsilon$. The family $a=4t^2$ above lies outside these three
regimes. For full height $X=a-2$ see \cite{Full} and the
broader ordinary comparison proposed in \cite{FourFull} for
$\ell(\lambda)=a$ and $\lambda_3\le4$.
Our proof of Theorem~\ref{main} uses none of these estimates.

\topic{The comparison at a single dimension}
For an integer $h>0$ write $[h]=(x^h-x^{-h})/(x-x^{-1})$ for the
$h$-dimensional irreducible character of $\SL_2$, and extend by
$[0]=0$, $[-h]=-[h]$. A character is genuine if all its irreducible
multiplicities are nonnegative. Write $A\succeq B$ if $A-B$ is
genuine. Write $m_h(A)$ for the multiplicity of $[h]$ in $A$.

Transposing the tail gives the two-row label $(X,J)$.
For $1\le J\le X\le a-2$, put $h=p-s+1$.
Proposition~\ref{prop:gap} and Lemma~\ref{lem:divide} express
$c_{a,a+2}(\lambda)$ as the multiplicity of $[h]$ in
$\Pi+(x^a+x^{-a})T$, where $\Pi$ and $T$ are genuine characters
depending on $a,X,J$. Since $(x^a+x^{-a})[d]=[a+d]-[a-d]$,
only $h<a$ can give a loss. In that case
\[
 c_{a,a+2}(\lambda)=m_h(\Pi)+m_{a+h}(T)-m_{a-h}(T).
\]
For $(a,b)=(8,10)$ and $\lambda=(39,39,2)$ we have $h=1$.
The shifted term contributes $m_9(T)-m_7(T)=9-12=-3$.
The unshifted term contributes $m_1(\Pi)=6$, so
$c_{8,10}(39,39,2)=3$ (Section~\ref{sec:hook}).

Sections~\ref{sec:identity} and~\ref{sec:divide} isolate the
shift at gap two. The identity can be checked directly by seven
eliminations, or deduced from the expansion at arbitrary gap. Section~\ref{sec:analytic} compares the reflected
multiplicities by Fourier inversion and bounds the loss when the
sample sizes stay small. In Section~\ref{sec:finite} the difference of
the column heights gives the exponent of a determinant that
transfers two factors from one symmetric power to another.
That argument accounts for the parity in Corollary~\ref{cor:odd}.

For larger gaps Section~\ref{sec:poles} and
Appendix~\ref{sec:general} give a different expansion from
\cite{Shifted}. Already at gap four two terms can have poles which
cancel only in their sum. Section~\ref{sec:roots} gives a determinant
proof in the full-height case. Section~\ref{bd:columns} explores
extensions when more than two columns occur below the first two rows.
Appendix~\ref{sec:third} computes the first correction from a third
letter at gap one. The proposed ranges in Section~\ref{bd:columns}
and the final sign tests in Appendix~\ref{sec:third} are preliminary
and play no role in Theorem~\ref{main}.

If $a=1$ the two orders agree. For $X>a-2$ and $X>0$ the source
$\Sym^a(\Sym^b V)$ has no such constituent by Pieri's rule.
We may therefore take $a\ge2$ and $X\le a-2$ when proving the
inequality. The equality for $J=0$ will follow without a height
restriction.

\section{A character at gap two}\label{sec:identity}

\subsection{Extracting the two columns}
The bound $\lambda_3\le2$ lets us replace the tail by its transpose
and use just two letters to describe it. To read off the binary
multiplicities we must still account for the interactions between
these letters and the first two rows.
Take binary letters $1,q$ and a second alphabet $Y$. Transpose
the Schur functions in $Y$ by the usual involution $\omega$ and
then evaluate at $Z=(u,v)$. Put
\[
 e=u+v,\qquad w=uv,\qquad N(t)=1+et+wt^2,\qquad D=N(1)N(1/q).
\]
For $c\ge1$ the result of this operation on the series
$\sum_{d\ge0}t^d h_d[h_c]$ is
\[
 F_c(t)=\frac{\prod_{j=0}^{c-1}N(tq^j)}
 {\prod_{j=0}^c(1-tq^j)\prod_{j=0}^{c-2}(1-twq^j)}.
\]
To see the signs, use
$\sum_{d\ge0}t^dh_d[f]=\exp(\sum_{m\ge1}p_m[f]t^m/m)$.
The summand of transverse degree $k$ in $h_c$ is
$h_{c-k}(1,q)h_k(Y)$. Transposition sends the last factor to an
elementary symmetric function, so only $k=0,1,2$ survive. On a
power-sum monomial of degree $k$ the $m$th Adams operation
commutes with transposition up to $(-1)^{(m-1)k}$. Thus the
$k=1$ factor contributes exterior powers, while the other two
contribute symmetric powers. See \cite[Ch.~I]{Mac} for these
symmetric-function conventions.

For general $a\le b$ set
\begin{equation}\label{eq:cross}
 \Delta=\frac{[t^b]F_a(t)-[t^a]F_b(t)}{D},
 \qquad
 c_{a,b}(\lambda)=[q^s s_{(X,J)}(Z)](1-q)\Delta .
\end{equation}
For the second equality, the alternant formula \cite[Ch.~I, \S3]{Mac}
gives, for a symmetric polynomial $f$ in $z=(x_1,x_2,Y)$,
\[
 [s_\lambda]f=[z^\lambda]f(z)\prod_{i<j}(1-z_j/z_i).
\]
Take $|Y|\ge X+J$. Then specialization to $Y$ loses no
symmetric functions through transverse degree $X+J$, so we
may apply $\omega$ before specializing to two letters.
The factors internal to $Y$ extract the Schur coefficient
of type $\gamma$ after multiplication by the cross product.
The cross product
$\prod_{y\in Y}(1-y/x_1)(1-y/x_2)$ becomes
$\prod_{i=1}^2N(1/x_i)^{-1}$ after transposition. Schur extraction
in $Y$ now asks for the transposed type $(X,J)$, since $\omega$
is an isometry. Set $x_1=1,x_2=q$. The binary Weyl factor is
$1-q$, and homogeneity determines the first exponent. All divisions
in the transverse letters here are expansions at zero.

For a series $H$ in $Z$ with binary coefficients define
$\widehat H=q^{-ab/2}H(q;q^{1/2}u,q^{1/2}v)$, with $q=x^2$.
Write $\langle A\rangle_{h;\nu}$ for the multiplicity of
$[h]s_\nu(Z)$ in $A$. Centering in \eqref{eq:cross} gives
\[
 c_{a,b}(\lambda)=\langle\widehat\Delta\rangle_{p-s+1;(X,J)}.
\]
Indeed the weights $q^s,q^{s-1}$ at transverse degree $X+J$
become $x^{s-p},x^{s-p-2}$. Their difference extracts dimension
$p-s+1$. This applies to dominant $\lambda$, including $p=s$.

\subsection{The identity}
Write $\Sym_z$ and $\bigwedge_z$ for the series of symmetric and
exterior powers graded by $z$. A subscript $d$ on a series denotes
its coefficient of $z^d$, taken as zero for $d<0$. For $b=a+2$ put
\begin{align*}
 P&=(1-wz^2)\Sym_z\big((1+w)[a+3]\big)
                       \bigwedge\nolimits_z(e[a]),\\
 V&=\Sym_z\big([a+1]+w[a+3]\big)\bigwedge\nolimits_z(e[a]),\\
 T&=\Sym_z\big((1+w)[a+2]\big)\bigwedge\nolimits_z(e[a-1]).
\end{align*}
All three series have genuine coefficients. In $P$ the quadratic
factor removes the ideal of the invariant pairing between the
two distinct copies of $[a+3]$. This pairing transforms as $w$
under $\GL_2$ on $Z$. It is a nonzero polynomial even when the
binary form is alternating. Multiplication by it stays injective
after tensoring with the exterior algebra.

\begin{proposition}\label{prop:gap}
For $a\ge2$, $b=a+2$ and $d=a-2$ one has
\begin{equation}\label{eq:gap}
 \widehat\Delta=w\left(\frac{[2][a+1]}{[a]}P_d+wV_d\right).
\end{equation}
In particular $c_{a,b}(\lambda)=0$ for $J=0$.
\end{proposition}

\begin{proof}
Apply the expansion of Proposition~\ref{prop:kernel}
in Section~\ref{sec:poles} with $g=2$. Appendix~\ref{sec:general}
proves it independently of the present calculation. In that notation
$K_1=(1+q)(1-q^{a+1})/(1-q^a)$. The second term gives
\[
 (1-\zeta)K_2=(1-t)(1-q^bt)\pmod{t^{a-1}},
\]
by summing the geometric progression in the coefficient of the
auxiliary variable. Put $q=x^2$, replace $u,v$ by $xu,xv$ and set
$z=q^{b/2}t$. The two symmetric strings in $B_{b-2}(t)$ become
$[b+1]$ and $w[b+1]$. The exterior strings give $e[b-2]$.
In the first term $1-\zeta$ becomes $1-wz^2$ and
$K_1=q[2][a+1]/[a]$. In the second term $(1-t)(1-q^bt)$ removes
the endpoints of the pure symmetric string. Both terms carry
the factor $q^{a+2+b(a-2)/2}=q^{ab/2}$, cancelled by centering.
This proves \eqref{eq:gap}. The factor $w$ rules out $J=0$.
\end{proof}

\topic{An optional check at gap two}
For a direct verification one can eliminate seven coefficients in
a polynomial of degree ten. In the uncentered variables put
$r=q^a$, $L=q^2r$, $B=w/q$, $C=wqr$ and
\[
 A(t)=\frac{\prod_{i=1}^{a-1}N(tq^i)}
 {\prod_{i=0}^{b}(1-tq^i)\prod_{i=-1}^{b-1}(1-twq^i)}.
\]
Cancellation gives $F_a-t^2F_b=A\Psi$, where
\[
 \Psi=N(t)(1-Bt)(1-Ct)
 \big((1-Lt)(1-qrt)(1-wrt)(1-wrt/q)-t^2N(rt)N(qrt)\big).
\]
Set
\[
 H=(1+q)(1-qr)(1-wqrt^2)+(1-r)w(1-t)(1-Lt).
\]
We claim
\begin{equation}\label{eq:cert}
 (1-r)[t^b]A\Psi=rwD[t^{a-2}]A(t)N(rt)H(t).
\end{equation}
Let $Y_0=N(rt)(1-t)(1-Bt)$ and $U=L N(t)(1-Lt)(1-Ct)$.
As $A(qt)/A(t)=LY_0(t)/U(qt)$, each polynomial
$W_i=t^i(q^iY_0-U)$ satisfies $[t^b]AW_i=0$. In fact $AW_i$
is $K_i(qt)-LK_i(t)$ for $K_i=t^iAU/L$ and $L=q^b$.

Starting with $Q=(1-r)\Psi-rwDt^4N(rt)H$, replace
$Q$ by $([t^j]W_i)Q-([t^j]Q)W_i$ for
\[
 (i,j)=(0,0),(1,1),(2,2),(3,3),(6,10),(5,9),(4,8)
\]
in order. The pivots are $q^i-L$ for the first four and
$w^2r^2q^{-1}(q^i-q^6r)$ for the last three, all nonzero.
Collecting like terms in $q,r,e,w,t$ leaves successively
$750,959,1253,1187,1519,1521,0$ nonzero monomials. This is
a finite polynomial check. The script \texttt{elimination.py} \cite{Checks}
repeats it using integer coefficients. This proves \eqref{eq:cert}
without the general expansion. In the notation of
Section~\ref{sec:poles}, $A(t)N(rt)=B_{b-2}(t)$ at $b=a+2$.
Divide \eqref{eq:cert} by $(1-r)D$. The two terms of $H$
give the two terms of \eqref{eq:gap} after centering.

\section{Removing the denominator}\label{sec:divide}

Let $G(n,k)=\bigwedge^k[n]=[n]!/([k]![n-k]!)$ be the centered
Gaussian binomial. Here $[n]!=\prod_{i=1}^n[i]$, and $G(n,k)=0$
outside $0\le k\le n$. Put $h_i[n]=\Sym^i[n]=G(n+i-1,i)$ for
$i\ge0$, with $h_i[n]=0$ for $i<0$. For all integers $k,l$ put
\[
 D_n(k,l)=G(n,k)G(n,l)-G(n,k+1)G(n,l-1).
\]
In particular $D_n(l-1,l)=D_n(k,-1)=0$.
For $k\ge l\ge0$ cancelling factorials gives
\[
 D_n(k,l)=\frac{[k-l+1]}{[n+1]}G(n+1,k+1)G(n+1,l).
\]
By exterior Cauchy $D_n(k,l)$ is the multiplicity space of type $(k,l)$
in $\bigwedge(e[n])$. Set $\partial_a=x^a+x^{-a}$.

Put $d=a-2$. Fix the symmetric degrees $i,j$ and exterior type $(k,l)$, where
$i+j+k+l=a-2$. Suppressing $w^j s_{(k,l)}(Z)$, the contributions
to $P_d,T_d$ are respectively
\begin{equation}\label{eq:stars}
\begin{aligned}
 P_*&=\big(h_i[a+3]h_j[a+3]-h_{i-1}[a+3]h_{j-1}[a+3]\big)D_a(k,l),\\
 T_*&=h_i[a+2]h_j[a+2]D_{a-1}(k,l).
\end{aligned}
\end{equation}
The subscript $*$ denotes the whole tuple $(i,j,k,l)$.

\begin{lemma}\label{lem:divide}
In degree $d=a-2$ one has
\begin{equation}\label{eq:divide}
 \frac{[2][a+1]}{[a]}P_d=P_d+\partial_a T_d+eT_{d-1}.
\end{equation}
\end{lemma}

\begin{proof}
The subtraction in $P_*$ respects the bidegree of the pairing,
so each $P_*$ is genuine. The expression in parentheses equals
\[
 \frac{[2a-k-l]}{[a+2]}h_i[a+2]h_j[a+2].
\]
Indeed $[n+i][n+j]-[i][j]=[n][n+i+j]$ with $n=a+2$.
Since $[2][a+1]=[a]+[a+2]$, it remains to use
\begin{align*}
 \frac{[2a-k-l]}{[a]}D_a(k,l)
 &=G(a+1,k+1)G(a-1,l)-G(a-1,k+1)G(a+1,l)\\
 &=\partial_a D_{a-1}(k,l)+D_{a-1}(k-1,l)+D_{a-1}(k,l-1).
\end{align*}
For the first line divide by $G(a+1,k+1)G(a+1,l)$ and multiply
by $[a][a+1]$. The assertion becomes
\[
 [2a-k-l][k-l+1]=[a+1-l][a-l]-[a-k][a-1-k].
\]
For the second line expand
$\bigwedge_z[a+1]=(1+\partial_a z+z^2)\bigwedge_z[a-1]$.
The two terms with one box removed are zero for invalid shapes.
Summing them gives $eT_{d-1}$ by Pieri's rule.
\end{proof}

By \eqref{eq:gap} and \eqref{eq:divide}, the only possible negative
term is $\partial_a T_d$. Its negative constituents have dimension
at most $a-1$, proving the first test of \eqref{eq:ranges}.
The multiplier $[a+1]$ in \eqref{eq:divide} is important. For $a=3$
the constant term in $Z$ of $[2]P_d/[a]$ is $[5]-[1]$.

For $J\ge1$, the terms of $P_d$ and $T_d$ that enter the answer
after the outer factor $w$ are precisely those with
\begin{equation}\label{eq:indices}
 k+j=X-1,\quad l+j=J-1,\quad i+j+k+l=a-2,\quad i,j\ge0,\quad k\ge l\ge0.
\end{equation}
In particular $r=a-k-1=a-X+j\ge2$ for $X\le a-2$.

\begin{lemma}\label{lem:short}
If $r=2$ and $X\le a-2$, then $P_*+\partial_a T_*$ is genuine.
\end{lemma}
\begin{proof}
Here $X=a-2$, $j=0$, $k=a-3$ and $i+l=1$. For $l=0$ use
$\partial_a[a+2]=[2a+2]+[2]$. For $l=1$ we have $a\ge4$ and
\[
 P_*=[a]\bigwedge\nolimits^3[a]-\bigwedge\nolimits^2[a],\qquad
 T_*=[a-1]\big(\bigwedge\nolimits^2[a-1]-1\big).
\]
Clebsch--Gordan gives
$\bigwedge^2[a]+\bigwedge^2[a-1]=[a]^2-[2a-1]$. Thus
\[
 P_*+\partial_a T_*=[a]\big(\bigwedge\nolimits^3[a]-[a]\big)
                  +[2a-1]\bigwedge\nolimits^2[a-1]+1.
\]
The multiplicity of $[a]$ in $\bigwedge^3[a]$ equals
$[q^{a-4}](1-q^2)^{-1}(1-q^3)^{-1}$. Indeed the top weight is
$3(a-3)$, and the first difference at distance $a-4$ from that
weight precedes the first numerator correction at $a-2$ in the
Gaussian binomial. Every nonnegative integer except $1$ is a sum
of twos and threes. For the exception $a=5$, $\bigwedge^3[5]$
contains $[7]$ and $[5][7]+1\succeq[5]^2$.
\end{proof}

\section{Fourier estimates for the individual multiplicities}\label{sec:analytic}

After removing the factor $w$, fix indices $i,j,k,l$ satisfying \eqref{eq:indices} at transverse type $(X-1,J-1)$,
where $1\le J\le X\le a-2$. Recall $P_*,T_*$ from
\eqref{eq:stars}. Write
\[
 M=\max(i,j,l),\qquad r=a-k-1=i+j+l+1=a-X+j .
\]
If $M$ is large, a single
Gaussian binomial in $T_*$ concentrates the Fourier integral near the
origin, where the shift $x^a+x^{-a}$ is positive. If $M$ is small, we
use $P_*$ as well. Its leading product has one more sampled point than
the leading product of $T_*$, and hence a larger dimension by a factor
of order $a$.

For a genuine nonzero character $F$ put
\[
 \widehat F(\theta)=F(e^{\mathrm i\theta/2})/F(1),\qquad
 K_h(\theta)=\sin(\theta/2)\sin(h\theta/2).
\]
Write $m_h(F)$ for the multiplicity of $[h]$. When all exponents of
$F$ have parity $h-1$, orthogonality gives
\begin{equation}\label{eq:weylint}
 \frac{m_h(F)}{F(1)}
   =\frac2\pi\int_0^\pi \widehat F(\theta) K_h(\theta)\,d\theta .
\end{equation}
Indeed $[d](e^{\mathrm i\theta/2})\sin(\theta/2)=\sin(d\theta/2)$,
and for $d\equiv h\bmod 2$ the product of the two sines integrates to
$\frac\pi2\mathbf 1_{d=h}$. At the other parity the multiplicity is
zero. Before dividing by the dimension, the integral formula
extends to virtual characters by linearity. The products in $P_*$ and in $(x^a+x^{-a})T_*$ all have the
same exponent parity $a-k-l\equiv p-s\bmod 2$. This follows from
$i+j+k+l=a-2$ and $k+l+2j=X+J-2$.

We use two descriptions of $\psi_{N,m}=\widehat{G(N,m)}$. It is the
characteristic function of the centered sum of a uniformly chosen
$m$-subset of $\{1,\ldots,N\}$, by the weights of $\bigwedge^m[N]$.
In particular $|\psi_{N,m}|\le1$. The Gaussian product gives
\begin{equation}\label{eq:sinc-product}
 \psi_{N,m}(\theta)=
   \prod_{v=1}^{m}
   \frac{\operatorname{sinc}((N-m+v)\theta/2)}
        {\operatorname{sinc}(v\theta/2)},\qquad
 \operatorname{sinc}(t)=\frac{\sin t}{t},
\end{equation}
with removable singularities filled in. Expanding at zero gives
$-\psi_{N,m}''(0)=m(N-m)(N+1)/12$.

\subsection{A large sample}

We will use the following estimate even when $a/M$ is unbounded.
The power $M^{-5/2}$ allows for a factor of order $M$ when we expand
the exterior determinant.

\begin{lemma}\label{lem:one-gaussian}
Suppose $a\ge400$, $M\ge200$, $a-1\le N\le2a$,
$M-1\le m\le M$ and $m\le N/2$. Then
\[
 \int_{\pi/a}^\pi \theta^2|\psi_{N,m}(\theta)|\,d\theta
 \le \frac{1}{1000a^3M^{5/2}} .
\]
\end{lemma}

\begin{proof}
Put $u=m/N$. The binomial law with parameters $N,u$ has mode $m$
and variance at most $m$. At least $3/4$ of its mass lies within
$2\sqrt m$ of $m$, so its mass at $m$ is at least $1/(8\sqrt m)$.
Conditioning independent Bernoulli choices on their number gives
\[
 |\psi_{N,m}(\theta)|=
 \frac{\big|[z^m]\prod_{v=1}^N(1-u+uz e^{\mathrm i v\theta})\big|}
      {\binom Nm u^m(1-u)^{N-m}} .
\]
On $|z|=1$ use $|1-u+ue^{\mathrm i t}|
\le \exp(-u(1-u)(1-\cos t))$ and
$|\sum_{v=1}^N e^{\mathrm i v\theta}|\le1/\sin(\theta/2)$.
The coefficient bound is therefore
\begin{equation}\label{eq:bernoulli-estimate}
 |\psi_{N,m}(\theta)|\le8\sqrt m\,
 \exp\left(-m(1-u)\left(1-\frac{1}{N\sin(\theta/2)}\right)\right).
\end{equation}

Scale the integral by $1000a^3M^{5/2}$. On $[\pi/a,4\pi/a]$ we have
$1/\sin(\theta/2)<0.64a$. Since $N\ge a-1$ and $u\le1/2$,
the exponent in \eqref{eq:bernoulli-estimate} is at most
$-0.179(M-1)$. The scaled contribution is at most
\[
 8000(4\pi)^3 M^3 e^{-0.179(M-1)}<1/3.
\]
On $[4\pi/a,\pi]$ we have $1/\sin(\theta/2)\le\pi/\theta\le a/4$,
giving exponent at most $-0.374(M-1)$. If $a\le100M$, the scaled
contribution here is at most
\[
 8000\pi^3(100M)^3 M^3 e^{-0.374(M-1)}<1/3.
\]

It remains to recover the factor $a^{-3}$ on this last arc when
$a>100M$. Then $N\ge a-1\ge100M$, so $u\le1/100$. In
\[
 |\psi_{N,m}(\theta)|=\binom Nm^{-1}
 \left|[z^m]\prod_{v=1}^N(1+ze^{\mathrm i v\theta})\right|
\]
take the Cauchy radius $\rho=\min(m\theta/\pi,\sqrt u)$. The linear
term of the logarithm of the product is a geometric sum. Bounding
the other terms absolutely gives a log modulus at most
\[
 \frac{\rho}{\sin(\theta/2)}+\frac{N\rho^2}{2(1-\rho)}
 \le m+\frac{m}{2(1-\sqrt u)} .
\]
The mode bound gives
$\binom Nm\ge u^{-m}\exp(m(1-u))/(8\sqrt m)$.
Since $u+1/(2(1-\sqrt u))<\log 2$, it follows that
\[
 |\psi_{N,m}(\theta)|\le8\sqrt M
 \max\left\{\frac{2\pi}{N\theta},2\sqrt u\right\}^{m}.
\]
Bound the maximum by adding the two powers. With $v=4\pi/a$, use
$\int_v^\infty\theta^{2-m}\,d\theta=v^{3-m}/(m-3)$ and
$2\pi/(Nv)\le0.51$ for the first. For the second,
$a^3(2\sqrt{M/(a-1)})^{M-1}$ decreases for $a\ge100M$.
The two scaled bounds are thus
\[
 8000(4\pi)^3 M^3(0.51)^{M-1},\qquad
 8000\pi^3(100M)^3M^3(0.21)^{M-1}.
\]
Each is less than $1/3$. Indeed all four scaled bounds decrease for
$M\ge200$ by logarithmic differentiation. At $200$ they are less than
$0.044$, $10^{-7}$, $10^{-43}$ and $10^{-108}$, respectively, using
$\pi<22/7$ and $e^t\ge\sum_{j=0}^{100}t^j/j!$ for $t>0$.
\end{proof}

\begin{proposition}\label{prop:large-sample}
For $a\ge400$ and $M\ge200$, $(x^a+x^{-a})T_*$ is a genuine
binary character.
\end{proposition}

\begin{proof}
Write $A=T_*=G(a+1+i,i)G(a+1+j,j)D_{a-1}(k,l)$. We need only
test $1\le h<a$ at compatible parity. By \eqref{eq:weylint},
\[
 \frac{m_{a+h}(A)-m_{a-h}(A)}{A(1)}
  =\frac4\pi\int_0^\pi
     \widehat A(\theta)K_h(\theta)\cos(a\theta/2)\,d\theta .
\]
On $0<\theta<\pi/a$ use the product form
\[
 D_{a-1}(k,l)=\frac{[k-l+1]}{[a]}G(a,k+1)G(a,l)
\]
obtained by cancelling Gaussian factorials. All sine indices are
at most $2a$, so the integrand is nonnegative there.
As $A$ is genuine, $\widehat A$ is a characteristic function.
Its variance satisfies
\[
 -\widehat A''(0)\le
 \frac{2M(2a)(2a+1)+(4M+1)a(a+1)}{12}\le2Ma^2 .
\]
Indeed the exterior samples have sizes $r\le3M+1$ and $l\le M$
after complementing the first. The normalized quotient of brackets
contributes $((k-l+1)^2-a^2)/12\le0$ to the negative second
logarithmic derivative.
Thus $\cos t\ge1-t^2/2$ gives $\widehat A\ge3/4$ on
$[0,1/(2a\sqrt M)]$. There $\cos(a\theta/2)\ge4/5$ and
$K_h(\theta)\ge h\theta^2/\pi^2$. Before the factor $4/\pi$ this
gives a contribution of at least
\[
 \frac{h}{40\pi^2a^3M^{3/2}}>\frac{h}{400a^3M^{3/2}} .
\]

Beyond $\pi/a$ expand the determinant instead. In each nonzero
product one factor satisfies Lemma~\ref{lem:one-gaussian}. If
$M=i$ or $M=j$, take that symmetric factor. Otherwise the exterior
sample of size $l$ or $l-1$ works since $2l\le k+l\le a-2$.
All other normalized factors have modulus at most one. The dimension
of the first product divided by $A(1)$ is
\[
 \frac{(k+1)(a-l)}{a(k-l+1)}\le l+1,
\]
and the second ratio is smaller. Since $|K_h|\le h\theta^2/4$,
the absolute integral on this arc is bounded by
$2(M+1)h/(4000a^3M^{5/2})$, less than the positive contribution.
\end{proof}

\subsection{Bounded samples}

Here we estimate a product of Gaussian binomials directly. Close to
zero the sine formula suffices. Farther away, several denominator
sines can be small at once. We remove the denominators by expanding
the condition that a sample has distinct entries.

\begin{lemma}\label{lem:bounded-samples}
Suppose $a\ge10^{12}$, $1\le h<a$, and $V$ is a product of at most
four factors $G(N,m)$ with $|N-a|\le600$ and total sample size
$D=\sum m$ between $3$ and $1196$. Then
\begin{align*}
 \int_0^\pi|\widehat V(\theta)K_h(\theta)|\,d\theta
 &\le\frac h{a^3}
 \begin{cases}
  10^5(1+\log a),&D=3,4,\\
  3,&D\ge5,
 \end{cases}\\
 \int_0^\pi\widehat V(\theta)K_h(\theta)\,d\theta
 &\ge\frac{0.4h}{a^3D^{3/2}}\qquad(D\ge5).
\end{align*}
\end{lemma}

\begin{proof}
First we show
\begin{equation}\label{eq:cycle-tail}
 \int_{1/(2D)}^\pi\theta^2|\widehat V(\theta)|\,d\theta
 \le\frac1{a^3}
 \begin{cases}
  10^5(1+\log a),&D=3,4,\\
  0.01D^{-3/2},&D\ge5 .
 \end{cases}
\end{equation}
Up to a centering phase, each normalized factor is
\[
 \frac{1}{N(N-1)\cdots(N-m+1)}
 \sum_{\sigma\in S_m}\sgn(\sigma)
 \prod_{C\text{ cycle of }\sigma} S_N(|C|\theta),\qquad
 S_N(t)=\sum_{v=1}^N e^{\mathrm i vt}.
\]
In fact each tuple of labels contributes the sum of the signs of
its stabilizer, which vanishes exactly when a label repeats.
The product of the falling factorials exceeds
$(a-1800)^D>0.99a^D$, and there are at most $D!$ terms.

On this arc $|S_N(\theta)|\le\pi/\theta\le7D$.
For every integer $c\ge1$, periodicity and reflection give
\[
 \int_0^\pi|S_N(c\theta)|\,d\theta
 =\int_0^\pi|S_N(\theta)|\,d\theta
 \le\int_0^\pi\min(N,\pi/\theta)\,d\theta=\pi(1+\log N).
\]
If there are $v$ singletons and at least one longer cycle, use this
integral for one longer cycle. At most $\lfloor(D-v)/2\rfloor-1$
longer cycles remain, each contributing at most $a+600$.
Since $(7D)^2<a$ and $(1+600/a)^D<1.01$, the identity term and
all other terms together give the bound
\[
 50(7D)^D a^{-D}
 +50(1+\log a)D!\,(7D)\,a^{-1-\lceil D/2\rceil}.
\]
Here $(7D)^v\le(7D)a^{\lfloor v/2\rfloor}$, and the factor $50$
includes the bound $\theta^2\le\pi^2$. For $D=3,4$ multiplying
by $a^3/(1+\log a)$ gives less than $34000$. For $D\ge5$ multiply
by $a^3D^{3/2}$. Both terms decrease with $a$, and their successive
ratios from $D$ to $D+2$ are bounded respectively by
\[
 (1+2/D)^{3/2}e^2\,\frac{(7(D+2))^2}{a^2},\qquad
 (1+2/D)^{5/2}\frac{(D+2)^2}{a},
\]
both less than one. At $a=10^{12}$ the scaled sums for $D=5,6$
are less than $0.00007$ and $0.00064$, using $\log 10<2.31$.
This proves \eqref{eq:cycle-tail}.

For $0<\theta\le1/(2D)$ the denominator arguments in
\eqref{eq:sinc-product} are at most $1/4$ and the numerator indices
are at least $a-1800$. Consequently
\begin{equation}\label{eq:small-sinc}
 |\widehat V(\theta)|\le\min\{1,(2.04/(a\theta))^D\}.
\end{equation}
Using $|K_h|\le h\theta^2/4$ and splitting at $2.04/a$, we bound
the absolute integral on this interval by
\[
 \frac{h(2.04)^3}{4a^3}
 \begin{cases}
  1/3+\log a,&D=3,4,\\
  1/3+1/2,&D\ge5 .
 \end{cases}
\]
Indeed one can use exponent three in the first case and five in the
second. Together with \eqref{eq:cycle-tail} this proves the upper bounds.

Suppose now $D\ge5$. The integrand $\widehat V K_h$ is nonnegative
on $[0,6/a]$, since every numerator index is at most $a+600$.
On $[0,4/(a\sqrt D)]$, the inequality
$\operatorname{sinc}(t)\ge1-t^2/6$ for $t\ge0$ gives
\[
 \widehat V\ge (1-0.67/D)^D
 \ge e^{-0.67/(1-0.67/5)}>0.45,\qquad
 K_h\ge0.99\cdot0.86\,h\theta^2/4 .
\]
In units of $h/(a^3D^{3/2})$ the positive integral thus exceeds
$0.45\cdot0.99\cdot0.86\cdot64/12>2$. In the same units,
\eqref{eq:small-sinc} bounds the loss from $6/a$ to $1/(2D)$ by
\[
 \frac{D^{3/2}(2.04)^D6^{3-D}}{4(D-3)}<1.4 ,
\]
as the expression decreases from $D=5$. The remaining loss is
at most $0.01/4$ by \eqref{eq:cycle-tail}, proving the lower bound.
\end{proof}

\begin{proposition}\label{prop:bounded-pair}
If $a\ge10^{12}$ and $3\le r\le598$, the sum
$P_*+(x^a+x^{-a})T_*$ is a genuine binary character.
\end{proposition}

\begin{proof}
Expand $P_*$ into products of Gaussians. The leading product is
\[
 V=G(a+2+i,i)G(a+2+j,j)G(a,r+1)G(a,l),
\]
where $k$ has been complemented. Put $B=V(1)$ and
$D=i+j+r+1+l=2r$. Subtracting either the symmetric or the exterior
correction reduces $D$ by two. The corresponding dimension ratios
to $B$ are
\[
 \frac{ij}{(a+2+i)(a+2+j)},\qquad
 \frac{(r+1)l}{(a-r)(a-l+1)} ,
\]
each at most $10^6/a^2$. The double correction has the product
of these ratios and total size $D-4$. It requires $i,j,l\ge1$,
so $r\ge4$ whenever it occurs. All nonzero corrections thus have
total size at least four.

In $T_*$ the leading samples are $i,j,r,l$, of total size $D-1\ge5$.
Its dimension is at most $600B/a$ since
$\binom{a-1}r/\binom a{r+1}=(r+1)/a$ and the other populations
only decrease. The exterior correction has total size $D-3\ge3$
and dimension ratio $rl/((a-r)(a-l))\le10^6/a^2$ to this leading
product. All populations are within $600$ of $a$.

For $1\le h<a$ of compatible parity, measure multiplicities in units
of $2Bh/(\pi a^3)$. By \eqref{eq:weylint} and
Lemma~\ref{lem:bounded-samples}, $V$ contributes at least
$0.4/D^{3/2}$. The leading product of $T_*$ costs at most $3600/a$,
including the factor $|x^a+x^{-a}|\le2$. The other three products
of $P_*$ and the possible correction in $T_*$ cost at most
$5\cdot10^{11}(1+\log a)/a^2$ in total. Thus
\[
 \frac{3600}{a}+\frac{5\cdot10^{11}(1+\log a)}{a^2}
   < 4\cdot10^{-9}<\frac{0.4}{1196^{3/2}}\le\frac{0.4}{D^{3/2}} .
\]
Dimensions $h\ge a$ already have nonnegative multiplicities by
the shift formula and the genuineness of $P_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} in the ranges \eqref{eq:ranges}]
It remains to treat $1\le J\le X\le a-2$ and $h=p-s+1<a$.
Since $i+l=a-X-1$ and $j+l=J-1$, either $a-X\ge400$
or $J\ge400$ forces at least one of these two sums to be
at least $399$. Hence each of these conditions forces
$M\ge200$ in every summand and $a\ge400$, so
Proposition~\ref{prop:large-sample} applies to each shifted term.
For $a\ge10^{12}$ the same argument handles every $M\ge200$.
When $M<200$ we have $2\le r\le598$, and
Proposition~\ref{prop:bounded-pair} applies except at $r=2$,
which is covered by Lemma~\ref{lem:short}. Summing at the fixed
transverse type in \eqref{eq:divide} and adding the remaining genuine
characters gives the required nonnegative multiplicity of $[h]$.
\end{proof}

\section{Two columns of unequal heights}\label{sec:finite}

We now compare the two products in the exterior determinant directly.
The two factors are symmetric powers of binary forms. The difference
in their degrees suggests transferring two factors at a time.

Write $B_m=\Sym^m\C^2$, of character $[m+1]$. We identify these
modules with their duals by the invariant pairings. The Gaussian
formula gives $G(a,m)=\Sym^{a-m}B_m$ as characters, and
$\Sym^r B_m\simeq\Sym^m B_r$ by Hermite reciprocity.

For $(m,n)=(2,0)$ the injection below is multiplication by
the discriminant of a binary quadratic, since $B_0=\C$.
For larger $n$ a regular sequence plays the role of that
single invariant.

\begin{lemma}\label{lem:quadratic}
Let $m>n\ge0$, with $\delta=m-n$ even and
$\delta\ge(n+1)(n+2)-2$. For $0\le\rho<\sigma$ there is an
$\SL_2$-equivariant injection
\begin{equation}\label{eq:transfer}
 \Sym^\rho B_m\otimes\Sym^{\sigma+2}B_n
 \lhook\joinrel\longrightarrow
 \Sym^{\rho+2}B_m\otimes\Sym^\sigma B_n .
\end{equation}
\end{lemma}

\begin{proof}
Realize $\Sym^2 B_n$ as symmetric biforms of bidegree $(n,n)$.
Multiplication by the $\delta$th power of the bracket
$\det(u,v)$ preserves symmetry and embeds this space into
$\Sym^2 B_m$. The images of a basis are
$N=(n+1)(n+2)/2$ quadratics in $U\in B_m$. Together they give
a symmetric tensor $H(U)\in\Sym^2 B_n$. Explicitly, apply
the dual of the bracket embedding to $U^2$, using the invariant
pairings to identify each space with its dual. On polynomials
in $U$ and $Y\in B_n$ use the equivariant operator
\[
 F\longmapsto H(U)(\partial_Y,\partial_Y)F .
\]
We first show that the entries of $H$ form a regular sequence.
This will allow us to treat them as independent variables.

Every nonzero linear combination of the quadratics has matrix
rank at least $\delta+1$. Indeed, dehomogenize its biform and write
it as $\sum_{i=1}^r f_i(z)g_i(w)$ with $r$ its rank and the $g_i$
linearly independent. If $r\le\delta$, divisibility by $(z-w)^\delta$
forces the derivatives in $w$ of orders $0,\ldots,r-1$ to vanish
on the diagonal. The Wronskian of the $g_i$ is nonzero, as is seen
by choosing a basis of distinct degrees and taking the leading
Vandermonde determinant. Thus all $f_i$ vanish, a contradiction.

The locus of dependent gradients lies in the union of the kernels
of these matrices. The incidence variety over $\mathbb P^{N-1}$
has fibres of dimension at most $m-\delta=n$, so this locus has
dimension at most $N-1+n\le m+1-N$. A component of the common zero
set of larger dimension would contain a point of independent
gradients, where the local dimension is exactly $m+1-N$.
Thus the ideal has height $N$ and the quadratics form a regular
sequence in the Cohen--Macaulay polynomial ring \cite{Eisenbud}.
Indeed, localize at the homogeneous maximal ideal and apply the
dimension criterion \cite{CM}. Any nonzero graded kernel of a
successive multiplication would survive this localization.
The ring is free over
the polynomial algebra in the entries of $H$, placed in degree two.
Indeed, homogeneous lifts of a basis modulo these entries span
over the formal polynomial algebra by induction on degree, and
regularity gives equality of Hilbert series.

In this free basis it suffices to prove injectivity for a symmetric
matrix $H$ of indeterminates. Suppose $F(H,Y)\ne0$ is in the kernel,
of $H$-degree at most $\rho/2$ and $Y$-degree $\sigma+2$. Replace
$H$ by $H+tL^2$ with $L\in B_n$ a new variable, and write $t^v F_v$
for the leading term of $F(H+tL^2,Y)$. Keeping $H$ arbitrary ensures
that $F_v\ne0$. It has $L$-degree $2v\le\rho$.
The coefficient of $t^{v+1}$ in the operator
equation gives $(L\cdot\partial_Y)^2F_v=0$.
In the Fischer inner product, where monomials are orthogonal with
squared norms the products of the exponent factorials, the adjoint
of $E=L\cdot\partial_Y$ is $Y\cdot\partial_L$. Thus
$E^*E-EE^*$ acts by $\deg_Y-\deg_L$. On each bihomogeneous component
\[
 \|EF\|^2=\|E^*F\|^2+(\deg_Y-\deg_L)\|F\|^2.
\]
The difference of degrees is positive
on both steps, since $\sigma+2-2v-2\ge\sigma-\rho>0$.
Both steps are injective, a contradiction.
\end{proof}

\begin{proof}[Proof of the unequal-height assertion of Theorem~\ref{main}]
Assume $1\le J\le X\le a-2$. For each term in \eqref{eq:indices} put
\[
 m=k+1=X-j,\qquad n=l=J-1-j,\qquad
 \rho=a-1-m,\quad \sigma=a-1-n.
\]
In the proof of Lemma~\ref{lem:divide} the contribution of
$\partial_a T_d+eT_{d-1}$, apart from the common symmetric powers,
is
\[
 G(a+1,m)G(a-1,n)-G(a-1,m)G(a+1,n).
\]
This is target minus source in \eqref{eq:transfer}. Since
$m-n=X-J+1$ and $n\le J-1$, the lemma applies under the stated
condition. Adding the genuine contributions of $P_d$ and $wV_d$
proves the assertion.
\end{proof}

\subsection{A sum of two cubes}
For $J=2$ the transfer covers every odd $X\ge5$.
We now treat the remaining odd case $X=3$. The term $j=1$ already satisfies
Lemma~\ref{lem:quadratic}, so we need \eqref{eq:transfer} for
$(m,n)=(3,1)$ and $\sigma=\rho+2$.

Suppose $F(U,Y)$ is in the kernel of the same operator, of bidegree
$(\rho,b_0)$ with $b_0=\rho+4$. Put $U=\alpha u^3+\beta v^3$
for binary vectors $u,v$. This parametrization is dominant, since
the derivatives in $u,v$ at the two coordinate vectors with
$\alpha=\beta=1$ span $B_3$. Evaluating the biform shows that
$H(U)$ is a nonzero constant times $\alpha\beta\det(u,v)^2uv$.
For independent $u,v$ the equation
$(u\cdot\partial_Y)(v\cdot\partial_Y)F=0$ implies
\[
 \det(u,v)F(U,Y)=A\det(u,Y)^{b_0}+B\det(v,Y)^{b_0},
\]
where $A,B$ are polynomials in $\alpha,\beta,u,v$. Indeed, the two
powers are independent off the bracket divisor. The minor from
the coefficients of $Y_2^{b_0}$ and $Y_1Y_2^{b_0-1}$ is, up to a constant,
$\det(u,v)(u_1v_1)^{b_0-1}$, and the opposite minor from $Y_1^{b_0}$ and
$Y_1^{b_0-1}Y_2$ is proportional to
$\det(u,v)(u_2v_2)^{b_0-1}$. Since the remaining factors
are coprime, Cramer's rule leaves no denominator after
multiplication by the bracket.

If $F\ne0$, exchange the vectors if necessary so that $A\ne0$.
Write $A=\alpha^r\beta^s C$ with $r,s$ maximal. We claim that
$\det(u,v)^{r+s}$ divides $C$. To see this, set
\[
 v=u+\varepsilon w,\qquad
 \beta=t/\varepsilon,\qquad \alpha=c-t/\varepsilon .
\]
The cubic $U$ is regular at $\varepsilon=0$, as is $A$ by the
minor above for generic $u,w$. Hence $C$ vanishes to order at
least $r+s$. In the expansion
$C=\sum_j C_j(u,v)(\alpha+\beta)^{\rho-r-s-j}\beta^j$,
independence of $c,t$ gives vanishing of $C_j$ to order at least
$r+s+j$. Returning to the original scalar basis preserves order
at least $r+s$. These original coefficients are bihomogeneous in
$u,v$, so rescaling $v$ gives the same order at a general point
of the irreducible bracket divisor. This proves the claim.

The coefficient of $\alpha^j\beta^{\rho-j}$ in $A$ has bidegree
$(3j-b_0+1,3(\rho-j)+1)$ in $u,v$ by homogeneity. At $j=r$ and
$j=\rho-s$ these coefficients are nonzero. Their first and second
degrees, respectively, give $3r-b_0+1\ge r+s$ and $3s+1\ge r+s$.
Thus $r+s\ge b_0-2=\rho+2$, which is impossible.

\subsection{A hook below the first two rows}\label{sec:hook}
When $J=1$ the tail is $(2,1^{X-1})$. For a character formula
and a comparison at all heights for sufficiently large $a$,
see the drafts \cite{HookDrafts}. For $X=1$ the coefficient
difference is also given in \cite[Proposition~4.7]{DIP}. The direct
calculation here shows how much the shift alone can lose.
The transfer covers even $X$. Let $X$ be odd and $t=a-1-X\ge1$.
Only $j=l=0$ occurs in \eqref{eq:indices} and the $w^2V_d$ term
vanishes at type $(X,1)$. The same exterior determinant gives
\begin{equation}\label{eq:hook}
 \begin{aligned}
 {}[s_{(X,1)}]\widehat\Delta&=A+W(\Sym^{t+2} B_X-\Sym^t B_X),\\
 A&=\Sym^{a+2} B_t\otimes\Sym^{t+2} B_{X-1},\qquad
 W=\Sym^{a+1} B_t .
 \end{aligned}
\end{equation}
We first treat $X\ge3$. Since $(a+1)t$ is even, each irreducible
in $W$ is a $B_{2j}$. Clebsch--Gordan \cite{FH} gives a nonzero
equivariant quadratic $Q\colon B_X\to B_2\simeq\mathfrak{sl}_2$.
On $B_{2j}$-valued polynomials of degree $t$ in $Y\in B_X$ apply
the Lie action of $Q(Y)$. This raises the degree by two.

The kernel consists of $Q(Y)^j$ times scalar polynomials of degree
$t-2j$, where the power is ordinary multiplication of binary forms.
Indeed a nonzero Lie element is, up to conjugacy and scaling, diagonal
or nilpotent. Its kernel on $B_{2j}$ is the zero weight line or
the highest weight line, respectively, in each case spanned by
its $j$th power as a form. The coordinates of $Q$ have no common
nonconstant divisor. Their greatest common divisor would be invariant
since $\SL_2$ has no nontrivial characters, and $B_X$ has no invariant
of degree one or two for odd $X$. Gauss's lemma gives coprime
coefficients also for $Q^j$. The scalar multiple over the fraction
field is therefore polynomial.

For each copy of $B_{2j}$ in $W$ the first factor of $A$ contains
a corresponding copy of $B_{t+2j}$. Multiplication of highest vectors
by a fixed highest vector in $B_t$ is injective and preserves their
independence. Put $k=t-2j\ge0$, ignoring zero kernels. Hermite
reciprocity and polarization of one factor give
\[
 \Sym^k B_X\simeq\Sym^X B_k\lhook\joinrel\longrightarrow
 B_k\otimes\Sym^{X-1}B_k\simeq B_k\otimes\Sym^k B_{X-1}.
\]
Since $X-1$ is even and at least two, $\Sym^2 B_{X-1}$ contains
both $B_4$ and $B_0$. Thus there are nonzero invariants of bidegrees
$(4,2)$ and $(0,2)$ in the polynomial ring on $B_1\oplus B_{X-1}$.
Multiplying by the first $j$ times and the second once embeds this
kernel into $B_{t+2j}\otimes\Sym^{t+2} B_{X-1}$. The direct sum of
the kernels therefore embeds into $A$, proving positivity in
\eqref{eq:hook}.

For $X=1$ the character is $A+\partial_a W$ with
$A=G(2a,a-2)$ and $W=G(2a-1,a-2)$. For $a\ge400$ apply
Proposition~\ref{prop:large-sample} with $M=a-2$.
Here is the complete finite check for smaller $a$. Let $W_a,A_a$
be the corresponding uncentered Gaussian polynomials. Starting
with $W_2=1$, use the Gaussian product to compute
\[
 A_a=W_a\frac{1-q^{2a}}{1-q^{a+2}},\qquad
 W_{a+1}=A_a\frac{1-q^{2a+1}}{1-q^{a-1}} .
\]
For reproducibility, each update $B=F(1-q^u)/(1-q^v)$ takes
$B_i=F_i-F_{i-u}+B_{i-v}$ in increasing order from $0$ through
$\deg F+u-v$, with out-of-range coefficients zero. For $F$ of
degree $D$, write $m_h(F)=F_i-F_{i-1}$ at $i=(D+1-h)/2$, taking
zero at nonintegral indices. For $2\le a<400$ and $1\le h<a$ the
tuples $(a,h,m_{a-h}(W_a)-m_{a+h}(W_a),m_h(A_a))$ with positive
third entry are precisely
\[
 (2,1,1,1),\quad(4,1,1,1),\quad(6,1,2,2),\quad(8,1,3,6).
\]
The script \texttt{one\_row.py} \cite{Checks} repeats the recurrence.
For instance $W_8$ has degree $54$, so for $h=1$ the entries
$m_7(W_8)$ and $m_9(W_8)$ are the first differences at indices
$24$ and $23$, respectively. They are $12$ and $9$.
Here $m_1(A_8)=6$ and the two initial rows have equal length
$(8\cdot10-2)/2=39$, giving the example in the introduction.
In the list above each fourth entry covers the third. This proves
$c_{a,a+2}(\lambda)\ge0$ for every $J=1$.

\section{Cancellation at larger gaps}\label{sec:poles}

What replaces the two terms of \eqref{eq:gap} when $g=b-a$ exceeds two?
There is an expansion with one term for each $1\le n\le g$, divisible
by $(uv)^n$. Its first two terms are always Laurent
polynomials. At $g=4$ the third and fourth can have opposite poles, even
on a tail of height four. This differs from
\cite[eq.~(4)]{Shifted}, whose individual summands are
monomial shifts of genuine binary characters.

We use $b>a\ge2$ throughout this section and Appendix~\ref{sec:general}.
Return to the uncentered letters of \eqref{eq:cross}. Write
$(A;q)_j=\prod_{i=0}^{j-1}(1-Aq^i)$, and use several entries before
the semicolon for a product. Let $C(n,j)$ denote the uncentered Gaussian
binomial $(q;q)_n/((q;q)_j(q;q)_{n-j})$, with value zero outside
$0\le j\le n$. It equals $q^{j(n-j)/2}G(n,j)$. Put
\[
 r=q^a,\qquad L=q^b,\qquad y=wt/q,\qquad \zeta=Lty,\qquad
 B_m(t)=\frac{\prod_{j=1}^m N(tq^j)}{(t,y;q)_{b+1}}.
\]
Define
\[
 K_1=C(g,1)\frac{1-L/q}{1-r},\qquad
 K_n=\frac{C(g,n)}{C(b-2,n-2)}
 [h^a]\frac{(th,Lth;q)_{n-1}}{(h,\zeta h;q)_{n-1}}
 \quad(2\le n\le g).
\]

\begin{proposition}\label{prop:kernel}
For $b=a+g$, $a\ge2$ and $g\ge1$,
\begin{equation}\label{eq:kernel}
 \frac{[t^b]F_a-[t^a]F_b}{D}
 =r[t^{a-2}] B_{b-2}(t)(1-\zeta)\sum_{n=1}^g w^n K_n .
\end{equation}
\end{proposition}

Appendix~\ref{sec:general} proves the identity. To extract a single
multiplicity, put $H_n=r[t^{a-2}]B_{b-2}(t)(1-\zeta)K_n$ and
\[
 R_n=[u^{X-n}v^{J-n}]H_n-[u^{X-n+1}v^{J-n-1}]H_n.
\]
Negative subscripts give zero. This is the Weyl factor $1-v/u$
after removing the determinant $w^n$. In particular
\[
 c_{a,b}(\lambda)=[q^s](1-q)\sum_{n=1}^{\min(g,J)}R_n .
\]
Take the binary coefficient after summation. The sum is Laurent
even when some $R_n$ have poles. For $n=2$, geometric summation gives
$(1-\zeta)K_2=C(g,2)(1-t)(1-Lt)$ through degree $a-2$ in $t$.
Thus, with an absent second term read as zero, the first two terms
after centering are
\begin{equation}\label{eq:twofirst}
 w\frac{[g][b-1]}{[a]}P_{a-2}+w^2G(g,2)V_{a-2},
\end{equation}
where the alphabets defining $P,V$ in \eqref{eq:gap} use $b-2$
in place of $a$, while the degree stays $a-2$. The factor $(1-t)(1-Lt)$ removes the two
extreme weights from the first symmetric alphabet.

\topic{One quadratic at adjacency}
For $g=1$, formula \eqref{eq:twofirst} gives the complete character,
recovering the comparison in \cite{Adjacent}. Indeed $[b-1]=[a]$.
With $E=[a+2]$ and $F=[a-1]$, the answer is
\[
 w[z^{a-2}](1-wz^2)\Sym_z\big(E\oplus w E\big)
       \bigwedge\nolimits_z(Z\otimes F).
\]
The invariant pairing between the two distinct copies of $E$
gives a nonzero quadratic of transverse character $w$. Multiplication
by it is injective in the polynomial ring, so the displayed expression
is the character of a quotient tensored with an exterior algebra.
This proves positivity at every height. At larger gaps a division in
the first term can no longer be avoided.

\begin{lemma}\label{lem:first-integral}
Each transverse Schur coefficient of the first term of
\eqref{eq:twofirst} is an integral Laurent polynomial with nonnegative
binary weight coefficients.
\end{lemma}

\begin{proof}
Consider the possible poles of $K_1$ at primitive roots $q$ of order
$d>1$ dividing $a$. If $b\equiv0,1\pmod d$, the numerator already
vanishes. Otherwise write $b\equiv h\pmod d$, $2\le h<d$, and set
$W=wq^{h-1}$. At this root, blocks of $d$ consecutive factors in the numerator and denominator
of $B_{b-2}$ are polynomials in $t^d$. Completing the last two denominator
blocks to full periods shows that $(1-\zeta)B_{b-2}$ is a series in $t^d$
times
\[
 R(t)=(1-Wt^2)
 \prod_{i=1}^{h-2}N(q^it)
 \prod_{i=h+1}^{d-1}(1-q^it)(1-wq^{i-1}t).
\]
Apart from $1-Wt^2$, the linear factors pair with weight product $W$.
Indeed the indices $i$ and $h-1-i$ pair in the first product, and
$i$ and $d+h-i$ pair in the second. Hence
$R(t)=-W^{d-2}t^{2d-4}R(1/(Wt))$.
The middle coefficient vanishes, and its index $d-2$ is the only
one congruent to $a-2$ in this degree range. This cancels every possible
pole. Division by the square-free monic polynomial $(1-q^a)/(1-q)$
preserves integrality, as do centering and Schur extraction.

For any genuine binary character $A$ with $A/[a]$ Laurent, expansion
from the highest weight gives
\[
 [x^m]\frac{A}{[a]}=
 \sum_{j\ge0}\big([x^{m+a-1+2ja}]A-[x^{m+a+1+2ja}]A\big)\ge0
 \quad(m\ge0).
\]
Each difference counts irreducibles. Symmetry gives the other weights.
Apply this to each transverse coefficient of $w[g][b-1]P_{a-2}$.
\end{proof}

For $\min(g,J)\le3$ every contributing term is separately Laurent. Indeed the
second term in \eqref{eq:twofirst} is genuine, and the entire left
side of \eqref{eq:kernel} has Laurent coefficients in each bidegree,
since $D$ has constant term one in $u,v$. Subtraction now deals with
the third term whenever no fourth term occurs.
Appendix~\ref{sec:general} gives an explicit formula
at $J=3$. Proposition~\ref{prop:congruence} there gives sufficient
conditions for $c_{a,b}(\lambda)\ge0$.
The next example shows that the bound on $\min(g,J)$ is sharp.

\begin{example}\label{ex:fifth}
Take $a=8$, $b=12$ and $(X,J)=(4,4)$. The tail $(2,2,2,2)$ admits,
for instance, the head $(44,44)$. We calculate before extracting a
binary multiplicity. The third summand of \eqref{eq:kernel} has a
simple pole at each primitive fifth root of unity.
\end{example}

\begin{proof}
Remove $r w^3 C(4,3)/C(10,1)$ and specialize the remaining expression
at such a root $q$. The factor removed has a simple pole. To extract
$s_{(1,1)}$ from the remainder we subtract the coefficient of $u^2$
from that of $uv$. The numerator of $B_{10}$ consists of two full
periods, so it contributes only its constant term to both coefficients.
The denominator is
\[
 (1-t^5)^2(1-w^5t^5)^2(t,wt/q;q)_3.
\]
Thus there is no $u^2$ term. Taking the two partial fractions at
$h=1,q^{-1}$ as in \eqref{eq:poles-partial}, the factor left from
$(1-\zeta)K_3$ after removal of the Gaussian ratio is, through degree six,
\[
 \frac{(1-t)(1-q^2t)}{1-q}
 \left(\frac{(1-qt)(1-q^3t)}{1-q^2wt^2}
       -q^4\frac{(1-t/q)(1-qt)}{1-wt^2}\right).
\]
Multiplication by $B_{10}$ and extraction of $w$ now give, with
$c=q^{-1}+1+q$,
\[
 \frac{(1-q^3t)(q^2t^2+ct)-q^4(1-t/q)(t^2+ct)}
 {(1-q)(1-t^5)^2}.
\]
The coefficient of $t^6$ is $2c(1-q^4)/(1-q)\ne0$. The fourth
summand must cancel the pole, since the sum and its first two
summands are regular there.
\end{proof}

\section{Removing a column of full height}\label{sec:roots}

For a diagram with at most two columns below its first two rows,
the presence of a column of height $a$ permits a comparison at
\emph{every} gap. We give a determinant proof of this case of
\cite{Full}. We use the repeated-point test
and the alternating and odd-weight constructions of
\cite[Case I, Sections~2--3]{Full}. The binary action controls the kernel
of the determinant construction.

We use a matrix of variables, one column (or slot) per symmetric
factor. A polynomial of degree $d$ in each of $n$ slots, symmetric
or alternating under their permutations, represents an element
of $\Sym^n\Sym^d V$ or $\bigwedge^n\Sym^d V$, respectively. The
coordinate functions of a slot are a copy of $V$. Highest vectors
of weight $\lambda$ on these matrices are spanned before imposing
the slot symmetries by products of flag minors. Each minor uses the
first $j$ rows, with $j$ running through the column lengths of
$\lambda$ \cite{Fulton}.

\begin{proposition}\label{prop:full}
If $b>a\ge2$, $\lambda\vdash ab$, $\ell(\lambda)=a$ and $\lambda_3\le2$,
then $c_{a,b}(\lambda)\ge0$.
\end{proposition}

\begin{proof}
For $a=2$ use Hermite reciprocity. If $\lambda_3\le1$,
the difference is zero by \eqref{eq:kernel} with $J=0$.
Otherwise write $\lambda-(1^a)=(p',s',1^h)$ with
$1\le h\le a-2$. Set $V=U\oplus W$ with $\dim U=2$ and $\dim V=a$.
Write $M(d)$ for the binary multiplicity space of transverse type
$(1^h)$ in $\bigwedge^a\Sym^d V$ after imposing the raising equations
from $W$ to $U$. All binary characters below are restricted to
$\SL(U)$. The total degree fixes the omitted determinant twist.

\topic{Column extraction}
Put $g=b-a$ and identify binary symmetric powers with their
duals via the invariant pairing. Write $H=\Sym^a U$, $A_i=\Sym^i H$ and
$G_h=\bigwedge^h\Sym^{a-3}U$. We claim that
\begin{equation}\label{eq:column}
 M(d)\simeq G_h\otimes A_{d+h+1-a}\qquad(d\ge a-2).
\end{equation}
For this calculation use the ordinary Gaussian polynomial
$C(m,j)=\prod_{i=1}^j(1-q^{m-j+i})/(1-q^i)$, zero outside
$0\le j\le m$. At binary weights $1,q$, column extraction in $W$
before imposing the raising equations gives
\[
 D(z)=[t^a]\frac{\prod_{i=0}^d(1+tq^i)}
                       {\prod_{i=0}^{d-1}(1-ztq^i)} .
\]
Indeed only $W$-degrees zero and one in each factor can contribute to
a column. Alternation on the $W$ letters changes the exterior power
on the corresponding binary factors into a symmetric power.
The cross factors of the Weyl denominator give
$((1+z)(1+z/q))^{-1}$, since multiplying columns and retaining only
the column term adds their lengths with coefficient one. Consequently
\[
 [z^h]\frac{D(z)}{(1+z)(1+z/q)}
   =q^{\binom{a-h}2}C(a-2,h)C(d+h+1,a).
\]
To verify the division multiply back. The coefficient of $z^j$
in $D$ is $q^{\binom{a-j}2} C(d+1,a-j)C(d+j-1,j)$.
Substitution of the product formula gives this coefficient as
$B_j+(1+q^{-1})B_{j-1}+q^{-1}B_{j-2}$, where $B_j$ denotes
the displayed right side with $h=j$ and $B_j=0$ for $j<0$.
The smallest binary second weight is $\binom{a-h}2\ge1$, so all
pairs obtained in this calculation lie above the column.
Centering the two Gaussians gives \eqref{eq:column}, since
$2\binom{a-h}2+h(a-2-h)+a(d+h+1-a)=ad-h$.

\topic{Interpolation}
Dividing by the determinant of the $a$ old slots identifies
the source at this tail with $M(b-1)=G_h\otimes A_{g+h}$.
Indeed a full column supplies a determinant in every product of flag
minors and the quotient alternates. Conversely multiplying such an
alternant by the determinant restores the original symmetry.
For the target take $P\in A_g\otimes M(a-1)$ and sum
\[
 \sum_{|I|=a}\det(X_I)\,
       P\big((u_j)_{j\notin I};(x_i)_{i\in I}\big),
       \qquad x_i=(u_i,w_i)\in U\oplus W.
\]
Here one fixes a highest coordinate for the column in $W$.
The determinant and the alternant use the same ordering of $I$.
The result is symmetric of degree $a$ in each slot, with the
appropriate raising equations.

The resulting map is $\SL(U)$-equivariant. To bound its kernel,
specialize the $g$ additional slots to copies
of the $a$ generic old slots, repetitions allowed. A surviving
determinant uses one representative of each class. All surviving
summands agree, so $P$ vanishes on every such multiset of binary points.
Evaluation of binary forms of degree $a$ at these $a$ distinct
projective points has kernel generated by
$\Theta(t)=\prod_{i=1}^a[t,u_i]$, with brackets denoting determinants.
Passing to symmetric powers, the kernel is the degree-$g$ part of the
ideal of this line. Division by $\Theta$ in the symmetric algebra
therefore gives a quotient in the remaining $g-1$ arguments.
It is polynomial in the old slots by Gauss's lemma, since the two
extreme coefficients of $\Theta$ are coprime products of coordinates.
Uniqueness preserves alternation and the raising equations. The old
degree drops to $a-2$ in each slot. Indeed the coefficients of $\Theta$ involve only the binary coordinates
and are symmetric in the old slots. Thus the kernel embeds into
$A_{g-1}\otimes M(a-2)$, and by \eqref{eq:column} it suffices to show
\begin{equation}\label{eq:skew}
 G_h\big(A_g A_h-A_{g+h}-A_{g-1}A_{h-1}\big)\succeq0 .
\end{equation}

\topic{The diagonal}
Multiplication $A_g A_h\to A_{g+h}$ restricts biforms to the diagonal.
For odd $a$ the invariant alternating form on $H$ embeds
$A_{g-1}A_{h-1}$ into this kernel by multiplication.
For even $a$ let $Q$ be the invariant symmetric form on $H$.
If $h$ is odd, define $w(X,Y)\in\mathfrak{sl}_2$ by dualizing
$B\mapsto Q(BX,Y)$ with the Killing form. It vanishes on the diagonal.
For generic $X$, three distinct roots already force its infinitesimal
stabilizer to vanish. Hence $Y\mapsto w(X,Y)$ is onto.
Every weight of $G_h$ is odd. A regular semisimple element therefore
acts invertibly on $G_h$. Acting by $w(X,Y)$ gives an injective map
on $G_h$-valued biforms of bidegree $(g-1,h-1)$ into the diagonal kernel.

If $a,h$ are even, polarize $A_{g+h}$ into $A_g A_h$ and reduce
modulo $Q(X,Y)A_{g-1}A_{h-1}$. This map is orthogonally equivariant.
By harmonic decomposition \cite{FH}, each irreducible summand contains
$Q(X,X)^k\ell(X)^{g+h-2k}$ for an isotropic linear form $\ell$,
and the summands are inequivalent. Take orthonormal $X=e_1,Y=e_2$
and $\ell=e_1^*+e_2^*+\sqrt{-2}\,e_3^*$. The polarized coefficient is
\[
 [t^g z^h](t^2+z^2)^k(t+z)^{g+h-2k}>0 .
\]
Indeed choose $z^{\min(2k,h)}$ from the first factor, using that
$h$ is even. Since $Q(X,Y)=0$, every summand survives in the quotient.
This proves \eqref{eq:skew}.
\end{proof}

\topic{The excess at adjacency}
When $g=1$ the lower bound \eqref{eq:skew} need not be the
whole surplus. Put $E=[a+2]$, $F=[a-1]$, $j=a-2-h$ and
$B_i=\Sym^i E$, where $B_i=0$ for $i<0$.
The character giving $c_{a,a+1}(\lambda)$ as the head varies is
\[
 (E B_{h-1}-B_{h-2})\bigwedge^j F
        +B_{h-2}\mathbf S_{(2,1^j)}F .
\]
To see this, extract type $(a-2,h)$ in the adjacent formula of
Section~\ref{sec:poles}. The second part of the exterior type,
the number of unmarked symmetric factors and the exponent selected
from $1-wz^2$ sum to one. Their three possible choices give the
three terms by exterior Cauchy.

The first term in parentheses times $\bigwedge^j F$ is exactly
the lower bound. After division by $G_h A_h$ the equality reads
\[
 [a+1]-\frac{[a+h+1]}{[h+1]}-\frac{[h]}{[a+h]}
       =\frac{[h][a-1][a+h+1]}{[h+1][a+h]} .
\]
This follows by expanding the quantum integers.
The remaining character vanishes at $h=1$ and is nonzero for
every $h\ge2$. At $(a,h)=(4,2)$ it adds six dimensions to the
bound of $35$. Identifying this difference with the cokernel of
the determinant construction would require equality in the kernel
estimate above.

\section{Extensions by column removal}\label{bd:columns}
We first give the exact coefficient identity used in this section.
The extensions that follow it are preliminary. They do not enter any
of the preceding arguments.

For $\lambda\vdash mc$ with $d=\ell(\lambda)\le m$, $\rho=\lambda-(1^d)$ and $c\ge1$,
one has
\begin{equation}\label{bd:cofactor}
 [s_\lambda]h_m[h_c]=[s_\rho]\sum_{j=0}^{m-d}
 (-1)^j h_j h_{m-d-j}[h_c]e_{d+j}[h_{c-1}].
\end{equation}
Indeed the dual Jacobi--Trudi determinant \cite[Ch.~I, \S3]{Mac} expanded in its first row gives terms
$(-1)^je_{d+j}s_{\rho/(j)}$. Take the weight $(c^m)$ in $m$
slots and then invariants under slot permutations. In fact, by
the Cauchy decomposition, applying this operation to $s_\lambda$
counts the copies of $\mathbf S_\lambda V$ in $\Sym^m(\Sym^c V)$.
In each term of the expansion the wedge
marks $d+j$ slots, taking one degree from each and imposing
the sign character there. The remaining slots are symmetric
of degree $c$. Moving the horizontal deletion to the other
side by Pieri gives \eqref{bd:cofactor}. In particular, at
$d=a$, $b=a+1$ the target minus the source on $\lambda$ is the
coefficient of $s_\rho$ in
\[
 h_a e_a[h_{a-1}]-h_1 e_{a+1}[h_{a-1}]-e_a[h_a].
\]

\subsection{How much can remain below two rows?}\label{bd:stable}
Write $g=b-a\ge1$ and suppose $d=a$. Put
$\rho=(p,s,\gamma)$, $h=|\gamma|$ and $m=\gamma_1$, using
$m=0$ for the empty partition. Proposition~\ref{prop:full}
treats $m\le1$. Here are the larger ranges obtained by
studying multiplication on binary forms.

\topic{Preliminary comparisons}
We propose $c_{a,b}(\lambda)\ge0$ under any one of the conditions
\begin{equation}\label{bd:limits}
\begin{array}{ll}
 a\ge5,    & h+m\le2a-2,\\
 a\ge10,   & h+m\le2a-1,\\
 a\ge1000, & h\le a+a/100-1 .
\end{array}
\end{equation}
The argument also gives $\gamma=(3^i,2^{a-2-2i},1^i)$
for $a\ge5$, $1\le i\le\lfloor(a-2)/2\rfloor$.
These extensions depend on the cohomology and multiplicity bounds
described below. We indicate where the arguments still need verification.

Write $V=U\oplus W$ with $\dim U=2$, $\dim V=a$. Set
$V_j=\Sym^j U$ and $B=V_a$
and let $M_D$ be the multiplicity space of $\mathbf S_\gamma W$
in $(\bigwedge^a\Sym^D V)^{U\otimes W^*}$, where the superscript
denotes annihilation by the operators replacing transverse letters
by binary ones. The binary module $M_{b-1}$ contains the source
multiplicity at $(p,s)$ by \eqref{bd:cofactor}. On old slots
with binary coordinates $u_i$, multiplication by
$F(l^a)=\prod_i l(u_i)$ defines
\[
 \pi_g\colon\Sym^g B\otimes M_{a-1}\longrightarrow M_{b-1}.
\]
For $m\ge2$ the proposed injection of its domain, twisted by
one determinant, into the target multiplies by the determinant
on the old slots and averages with the $g$ additional slots.
To test a kernel element $P$, specialize the additional slots
to copies of the old ones. The determinant forces one representative
of each class and the two alternating signs cancel. Thus $P$
vanishes on every multiset of the $a$ old binary points.
The kernel of evaluation on these points in degree $a$ is
generated by $\Theta(t)=\prod_i\det(t,u_i)$. Passing to symmetric
powers shows that $P$ is a multiple of $\Theta$ in the symmetric
algebra of binary forms. Its quotient has polynomial coefficients
by Gauss's lemma, since the extreme coefficients of $\Theta$
are coprime. The remaining test uses $a+1$ points with repetitions.
For the evaluation and division see Section~\ref{sec:roots}.
The additional step requiring verification is that the resulting collision
equations for the quotient of old degree $a-2$ force $\gamma$
to be a column whenever the quotient is nonzero.

For the first two bounds in \eqref{bd:limits} the proposed proof at
$m\ge3$ uses surjectivity of $B\otimes M_{D-1}\to M_D$ for $D\ge a$.
One takes the Koszul complex of the binary products on the old
slots together with the cochain complex for $U\otimes W^*$.
In cochain degree $q>0$ only product index $q+1$ can contribute
an incoming differential to the cokernel. The required vanishing
depends on stabilization of the binary highest spaces at the three
consecutive old degrees $D-q-2,D-q-1,D-q$. At $m=2$ the argument
uses instead an exterior multiplicity calculation and an explicit
nonzero determinant coefficient in the target. Both checks remain
necessary.

Here is why the exceptional shapes in the second bound can survive
a degree count. Removing a second determinant leaves the transverse
type $(2^i,1^{a-2-2i})$ on symmetric slots. At the possible incoming
term of old degree zero the first transverse letter occurs twice,
giving cochain factors $\epsilon_x\wedge\epsilon_y$.
In one old slot use binary coordinates $x,y$ and the corresponding
transverse coordinate $w$. Write $F=xF_x+yF_y$ and let $I_x,I_y$
denote contraction by $F_x,F_y$. For $\theta\in\bigwedge^{a-1} B$
set
\[
 R=\epsilon_x\wedge\epsilon_y\,\theta,\quad
 Q=w(\epsilon_y I_x-\epsilon_x I_y)\theta,\quad
 P=\tfrac12 w^2 I_y I_x\theta .
\]
The product differential $\partial=xI_x+yI_y$ and cochain
differential $\mathrm d w=x\epsilon_x+y\epsilon_y$ give
$\partial R=\mathrm d Q$, $\partial Q=\mathrm d P$, $\partial P=0$.
Additional exterior letters are spectators. These identities persist
after symmetrization and projection. They lift this term to a
cocycle, so it contributes no differential.

\topic{Relations for larger transverse degrees}
For the last range in \eqref{bd:limits} it suffices to dominate
the cokernel of $\pi_g$ by its kernel, in each binary type.
The following construction supplies explicit relations.
Choose $t$ occupied slots and $n=a-t\ge2$ remaining slots.
Take a simple graph with $m$ edges on the latter, of maximum
degree $r$. Let $D=a-2$. Suppose $D\ge n-1$ and that distinct
integers $r<k_i\le D$ sum to $h$, with decreasing rearrangement
dominated by $\gamma$. Then
\[
 A=\Sym^n V_{D-n+1}\otimes\bigotimes_{i=1}^t V_{D-k_i}
 \ \lhook\joinrel\longrightarrow\ M_D
\]
as binary $\SL_2$-modules. Indeed assign to each column of
$\gamma$ the occupied slots given by a semistandard tableau of
content $(k_i)$. Give each column a distinct graph edge. Form a
minor with these two binary slots and the assigned slots, using
the two binary rows and the initial transverse rows. Multiply
the minors by the binary brackets of all unused pairs among the
$n$ slots, multiply by the input polynomial and alternate.
In the transverse degrees $k_i$ the occupied slots must be fixed,
since no other slot can have transverse degree greater than $r$.
What remains is the input times the binary Vandermonde and
the transverse minors, up to a nonzero scalar.

If some $L=D-k_i>0$, this gives
$\Sym^{g-1} B\otimes A\hookrightarrow\ker\pi_g$.
Represent symmetric powers by polynomials in $T'\in B^*$.
For odd $a$ multiply by $(T'\otimes F)(v)$ for an invariant
skew tensor $v\in\bigwedge^2 B$. It vanishes at $T'=F$.
For even $a$ identify $T'$ with $\theta\in B$ by the invariant
symmetric form and use
$\sum_j F(A_j\theta) A_i^j$ on the input before insertion,
where $A_j,A^j$ are trace-dual bases of $\mathfrak{sl}_2$ and
$A_i^j$ acts on the chosen factor. Each scalar vanishes at
$T'=F$ by skew adjointness. To see injectivity, project to the
same transverse degrees and cancel the common minor factors.
View the remaining matrix over the fraction field of the
coefficients of $\theta$ and of the other binary slots. To exhibit
a nonzero maximal minor, set $\theta=x^a$ and specialize these slots to $(1,0)$.
On the remaining slot this sends $X^{L-v}Y^v$ to
$(aL/2-(a-1)v)X^{L-v+1}Y^v$. No coefficient vanishes since
$1\le L\le a-2$. Full rank at this specialization suffices.

The outstanding estimate at $h=a+e$ reduces the possible defects
to $\gamma=(m,\tau)$, $|\tau|\le2e$. It compares their multiplicity
with relations from profiles allowing repeated degrees. After
division by the number of standard tableaux of shape $\tau$,
the proposed upper bound is
$\exp((e+1)(2\log(a/(e+1))+20))$ and the lower bound in the
required binary types is $\exp(0.31a)$. The first is at most
$\exp(0.30a)$ for $e+1\le a/100$. The extension from the distinct
degrees above to repeated degrees, and the estimate for the
defects, need verification for the stated threshold.

\subsection{Other preliminary comparisons at full height}
Write $z_+=\max(z,0)$ and let $E_{x,i}=\sum_j x_j\partial_{(y_i)_j}$
transfer a letter from the old slot $y_i$ to the new slot $x$.
For the reverse transfer we write $E_{i,x}$.
The following ranges use different tests. We record their hypotheses
and the dependencies of the proposed inequalities $c_{a,b}(\lambda)\ge0$.

\topic{One complete column at adjacency}
For $a\ge3$, $g=1$, $\lambda_a=1$, the proposed comparison
covers the following cases.
\begin{itemize}
\item $\lambda_1\ge a(a+1)/2$ or
$\sum_{i\ge2}(\lambda_i-a+1)_+\le a-2$,
\item $\lambda_{a-1}\ge3$ for odd $a\ge5$, or
$\lambda_{a-1}\ge4$ for even $a\ge4$,
\item $\lambda_3\le3$ and $\lambda_4\le2$.
\end{itemize}
Here $\dim V=a$. For the first test the subtraction $h_1e_{a+1}[h_{a-1}]$
in \eqref{bd:cofactor} amounts to projecting away the image of
\[
 v\otimes(w_0\wedge\cdots\wedge w_a)\longmapsto
 \sum_i(-1)^i vw_i\otimes w_0\wedge\cdots\widehat w_i\cdots\wedge w_a
\]
with $v\in V$, $w_i\in\Sym^{a-1}V$. This map is injective.
In slot notation a kernel element has $x\cdot C=0$ with $C$
alternating on all $a+1$ slots including $x$. By permutation each
slot annihilates $C$ and generically they span. Let $P$ project
orthogonally off this image. Using $G=\prod_i E_{x,i}$ and $G_i$
with donor $i$ omitted, test an alternating input by both $PG$
and $H=G+\sum_i s_{xi}G_i$, with $s_{xi}$ exchanging slots.
Here $PH=H$ by substitution $x=-\sum_i y_i$ in the alternating
sum over the distinguished slot, where $y_i$ are the old slots.
Indeed this sum vanishes on $x\cdot C$ and its component of old
degrees $(a^a)$ has adjoint proportional to $H$.
On degrees $(a,(a-1)^a)$ the operators $R_i=s_{xi}E_{i,x}$
are self-adjoint and invertible by the degree gap of one. Since
$R_i s_{xi}G_i=G$, the mixed product $G^*H$ is self-adjoint.
Consequently $PG+\mathrm iH$ has kernel $\ker PG\cap\ker H$.

The remaining half-area estimate must rule out this joint kernel
at total transverse degree $\sum_{i\ge2}(\lambda_i-1)\le\binom a2+1$
relative to the first letter. Its two endpoint cases use cancellation
among profiles having maximal individual degree $a-1$.
The other tests depend respectively on simultaneous degree bounds,
cofactor transfer with a finite modular rank check in even order,
and binary extraction for a residual $(2,1^j)$. The latter
includes a separate calculation for $j=0$.

\topic{Two and three extra slots}
For $g=2,3$ the proposed comparison covers $\lambda_a\ge3$.
Beyond the cases with at least four columns the transfer argument
depends on the following kernel calculation. For odd $D\ge3$ and
$n=D+1$, on $\bigwedge^n\Sym^D V$ the kernel of
$\prod_{i=1}^n E_{x,i}$ is proposed to be
$\mathbf S_{(u,u)}V\oplus\mathbf S_{(D^n)}V$,
$u=D(D+1)/2$. Both summands are killed. In two variables the
output would require $n$ distinct degree-$(D-1)$ monomials.
In a product of $D$ determinants some determinant would receive
$x$ twice. Exhaustion of the kernel and recovery after partial
transfers are the steps needing verification.

For $g=2$ the further case $a\ge5$, $\lambda_a=2$,
$\lambda_{a-1}\ge3$ uses two complementary minors. One must
check the coefficient after binary restriction and the comparison
of cross Casimir eigenvalues on the remaining three-row type.
This leaves the case $\lambda_{a-1}=\lambda_a=2$ outside that
argument. For $g=3$ and $\lambda=(\nu+(3^{a-1}),2)$ the
additional ranges are $\ell(\nu)=2$ for $a\ge4$, and
$\ell(\nu)=3$, $\nu_3=1,2$ for $a\ge7$. The latter uses finite
binary multiplicity recurrences. An extension by simply cancelling
terms with three recipients fails, since the two alternating donor
lists can have a nonzero joint coefficient.

\subsection{Excess in the second row}\label{bd:excess}
Let $\beta=(\lambda_2,\lambda_3,\ldots)$,
$w=\lambda_2-a\ge2$, $E_*=\sum_{i\ge2}(\lambda_i-a)_+$ and
$d=\ell(\lambda)\le a$. Consider the proposed inequality $c_{a,b}(\lambda)\ge0$ in each
of the following ranges. At width $a+1$, see \cite{Width,Missing,Height}
for the centered polynomial method and earlier comparisons. The
draft \cite{Missing} also treats width $a+2$ when $\lambda_3\le a$.
Together with \cite[part A]{Profiles}, this already accounts for
the line $d\le3$, $w=2$ below.
\[
\begin{array}{ll}
 d<a, & E_*\le d-1,\\
 d=a,\quad g\ge2, & E_*\le a-1,\\
 d=a\ge6,\quad g=1, & E_*\le a-2,\\
 d\le3, & w=2,\\
 a\ge4, & \beta=(a+w,a^{a-3}),\quad w\le a,\\
 a\ge4, & \beta=(2a-1,a^{a-3},1).
\end{array}
\]
The first three bounds use complementation in width $a+w$.
A degree bound of $a$ in each slot becomes the requirement that each slot occur at
least $w$ times. For the columns exceeding width $a$, the
shortfalls in their complementary heights sum to $E_*$. Other
columns can supply these missing occurrences. One must verify
that this can be done simultaneously while isolating the
prescribed root set. The fourth range also requires a finite
comparison of the loss from the cap with a deletion kernel,
including ties of the second and third parts.

\topic{Near rectangles}
Let $b>a$. For tails $\beta=(a+w,a^{a-3},a-t)$, $0\le t\le a$,
suppose $\lambda_1=ab-|\beta|\ge a+w$. The proposed range is
$a\ge2^{16}$ and $0\le w\le a^2/1024$.
For $w<a$ or $(w,t)=(a,a)$ the argument uses the preceding
tests, the second-row comparison at $\lambda_2\le a+1$
\cite[Theorem~A and Section~2]{Maps}, and the adjacent two-column comparison
at $\lambda_a\ge2$ \cite[Sections~8--9]{Lift}. These inputs concern
the preliminary extension only. The direct estimate
covers $w\ge a$ and $2\le k=\lceil(2w-t)/a\rceil\le\lceil a/512\rceil$.
The bound on $\lambda_1$ gives $2w-t\le ag$, hence $k\le g$.

To bound the source, put the first coordinate of every slot
equal to one. The remaining polynomial is symmetric in the $a$
slots and has highest weight $\beta$. Adding multiples of the
first row to subsequent rows leaves it unchanged, so it depends
only on the slots with their mean subtracted. It determines the
original polynomial by homogeneity. Its extension from centered
slots by subtraction of the mean has degree at most $b$ in each slot.
Dropping this degree bound and removing $\det^a$ on the sum-zero
space leaves a rational highest weight with positive and negative
parts $(w)$ and $(t)$ and permutation character $\sgn^a$.
Before imposing the linear sums or the trace relation this counts
multisets of $a$ lattice points in $\mathbb Z_{\ge0}^2$ of sum
$(w,t)$, with distinct points for odd $a$. In the latter case
at least half have second coordinate at most one. Their first
coordinates occur at most twice, forcing
$w\ge a^2/16-a/4$, impossible in the direct range. For even $a$
bound the generating product over nonzero pairs at
$(e^{-u},e^{-v})$, where $u=(a/w^2)^{1/3}$, $v=(w/a^2)^{1/3}$.
Expanding the logarithm and using $(e^z-1)^{-1}\le1/z$ gives
\[
 m_{a,b}(\lambda)\le \exp\{uw+vt+\zeta(2)(u^{-1}+v^{-1})+\zeta(3)/(uv)\}
 \le \exp\{3.43(aw)^{1/3}\}.
\]
The corresponding preliminary target estimate uses the minimum
rank $a+k$, since multiplying by a pure first letter in $\Sym^a V$
can increase the first part. Set $p=\max(1,\lfloor(k-1)/2\rfloor)$,
$A=a$ except $A=a-\lfloor a/8\rfloor$ for $k=2$, and
\[
 L=4\left\lfloor\frac{\min((2A)^{3/4}p^{-1/4},a/p)}{16}\right\rfloor,
 \quad Q=\lfloor2A/L\rfloor,\quad D=\lfloor Q/(4p)\rfloor.
\]
The proposed bound is
\[
 m_{b,a}(\lambda)\ge\left(\frac{R^L}{(a+1)^6}\right)^p,\qquad
 R=\frac{3Q^2/4}{L/(4D)+3/2}.
\]
Each of $p$ disjoint sets of $L$ slots supplies a rectangle
$(A,A)$ in both alphabets. Use a repeated half-list of paired
degrees $Q\pm2j$ with $D$ choices of $j$ per set, increasing
individual entries by one to reach sum $A$ in the half-list.
The tensor product of the binary modules in a half-list has
dimension at least $(3Q^2/4)^{L/4}$. After doubling, Cauchy--Schwarz
gives at least $(3Q^2/4)^{L/2}/(a+1)^3$ invariants.
If their space is $Z$ and $G$ permutes equal degrees,
$\dim(Z\otimes Z)^G\ge(\dim Z)^2/|G|$ by self-duality.
Distributing the pairs evenly bounds $|G|$ by
$(L/(4D)+3/2)^L$. The remaining checks are independence modulo
the trace equations, completing both shapes with eight further
slots, and the uniform numerical comparison at the stated onset.

\section{Concluding remarks}
\topic{The role of parity} The transfer raises a question about Gaussian binomials. For
$0\le n<m\le a-1$ and $m-n$ even, does one always have
\[
 G(a+1,m)G(a-1,n)\succeq G(a-1,m)G(a+1,n)?
\]
The case $n=0$ is \cite[Theorem~5]{RS}, with parameters
$m+1$ and $a+1-m$. In general, use $\rho=a-1-m$ and
$\sigma=a-1-n$ in Lemma~\ref{lem:quadratic}. This proves the
inequality for $m-n\ge(n+1)(n+2)-2$, and the cubic construction
in Section~\ref{sec:finite} supplies $(m,n)=(3,1)$.
Thus it remains to treat even $m-n$ with
\[
 n\ge2,\qquad 2\le m-n<(n+1)(n+2)-2 .
\]
For $n=2$ the first tests have $m=4,6,8,10$.
A positive answer would remove the lower bound on $a$ in
Corollary~\ref{cor:odd}. Parity cannot be dropped. For
$(m,n)=(1,0)$ the difference is $[a+1]-[a-1]$.

\topic{Positivity of a single shift} For the characters \eqref{eq:stars}, take indices satisfying
\eqref{eq:indices} and $1\le J\le X\le a-2$. Put $M=\max(i,j,l)$.
Is $\partial_a T_*\succeq0$ whenever $M\ge7$?
No smaller integer could work. At $a=8$ and
$(i,j,k,l)=(6,0,0,0)$, the calculation in Section~\ref{sec:finite}
gives multiplicity $-3$ at dimension one. A positive answer would
replace both occurrences of $400$ in \eqref{eq:ranges} by $14$,
since $i+l=a-X-1$ and $j+l=J-1$.

Does the unshifted product compensate for the loss even for $M<7$, so that
$P_*+\partial_a T_*\succeq0$ for every such tuple?
Together with positivity for $M\ge7$, compensation for the
remaining tuples would remove the cutoff on $a$ altogether. The argument in
Section~\ref{sec:analytic} leaves $a<10^{12}$ with either $a<400$
or $M<200$. In the latter case the sample sizes are bounded, but
the populations may still be of order $10^{12}$. A negative
answer would leave open the possibility of cancellation between
different values of $j$ or compensation by the remaining characters
in \eqref{eq:gap} and \eqref{eq:divide}.

\section*{AI statement}
AI models assisted with proofs, computation, writing and review
(OpenAI GPT-6.3 Astra in Codex, Anthropic Claude Fable 5.2,
and Google Gemini Carbon).
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\appendix
\section{Proof of the expansion at arbitrary gap}\label{sec:general}

We prove Proposition~\ref{prop:kernel}. The two numerators on the
left of \eqref{eq:kernel} contain different numbers of factors $N$.
We first put both coefficients over the same product $B_b$. A pair
of Gaussian convolutions will then give the required sum, with
$n$ the sum of the two convolution indices.

\subsection{Changing the number of factors}
Use the notation of Section~\ref{sec:poles}, work over
$\mathbb Q(q,u,v)$ and set $Q=q^{-1}$.
For a rational function $f$ regular at $t=0$, put
$\langle f\rangle_m=[t^b]B_m(t)f(t)$. Write
\[
 c(t)=(1-t)(1-y),\qquad d(t)=(1-Lt)(1-Ly),\qquad
 e_j=1-\zeta q^j,\qquad f_j=(1-tq^j)(1-Ltq^j).
\]
All shifts act on $t$, so a shift by $q$ multiplies $y$ by $q$ and $\zeta$
by $q^2$. For $\rho=q^m$ let
\[
 E_\rho=1-\rho wt^2,\qquad Sf(t)=\frac{c(t)}{d(qt)}f(qt),\qquad
 R_\rho f=\frac{1}{1-\rho}\left(1-\frac{\rho}{L}S\right)
                   \left(\frac{f}{E_\rho}\right).
\]
For $1\le m\le b$ we have
\begin{equation}\label{eq:lifting}
 \langle N(t)f\rangle_{m-1}=L^{-1}\langle Sf\rangle_m,
 \qquad \langle f\rangle_{m-1}=\langle R_\rho f\rangle_m.
\end{equation}
The first identity follows by replacing $t$ by $qt$ in the coefficient
extraction, since $B_{m-1}(qt)N(qt)=B_m(t)c(t)/d(qt)$. Apply it to
$f/E_\rho$ and use $\rho N(t)=N(\rho t)+(\rho-1)E_\rho$ for the second.

Set $\eta=c(t)(1-qy)/(L(1-Lqt))$. Factoring
$F_a=B_{a-1}N(t)(1-y)(1-Ly)(rqt,ry;q)_g$ and applying
\eqref{eq:lifting} to $F_a$ and $t^g F_b$ gives
\begin{equation}\label{eq:both}
 [t^b]F_a-[t^a]F_b=\langle\eta(U-(qt)^g)\rangle_b,\qquad
 \eta U=R_L\cdots R_{rq}\big(\eta(rq^2t,rqy;q)_g\big).
\end{equation}
To write the other side in the same form, set
$H=t^g(1-\zeta)\sum_{n=1}^g w^{n-1}K_n$. Direct multiplication gives
\[
 \frac{D L^2t^2}{q}B_{b-2}
 =q^{-1}B_b-(1+q^{-1})d(t)B_{b-1}+d(t)d(t/q)B_{b-2}.
\]
After multiplication by $D$, the right side of \eqref{eq:kernel}
is therefore $\langle(rwq/L^2)\mathcal D H\rangle_b$, where
\begin{align}
 \mathcal D H
 &=q^{-1}H-(1+q^{-1})R_L(dH)+R_LR_{L/q}(d(t)d(t/q)H)\notag\\
 &=\frac{c(t)c(qt)}{q^2(1-L)(1-L/q)}
 \left(\frac{L^2 H(t)}{e_0e_1}
 -\frac{(q+1)L H(qt)}{e_1e_3}+\frac{q H(q^2t)}{e_3e_4}\right).
 \label{eq:three-shifts}
\end{align}
For the second equality collect the three shifts using
$d(t)-(1-L/q)e_1=(L/q)c(qt)$. For the unshifted coefficient the
numerator over $(1-L)(1-L/q)e_0e_1$ is
\[
 \frac{(1-L)(1-L/q)e_0e_1}{q}
 -(1+1/q)(1-L/q)e_0d(t)+d(t)d(t/q)
 =\frac{L^2}{q^2}c(t)c(qt).
\]

\subsection{Two Gaussian convolutions}
The $h$ successive operators starting at $\rho$ have the expansion
\begin{equation}\label{eq:iterated}
 R_{\rho q^{h-1}}\cdots R_\rho f
 =\frac{E_{\rho q^h}}{(\rho;q)_h}\sum_{k=0}^h
 (-\rho/L)^k q^{\binom k2} C(h,k)
 \frac{S^kf}{(\rho wt^2q^k;q)_{h+1}}.
\end{equation}
For $h=0$ both sides equal $f$. The next operator cancels the
leading $E$ factor. The coefficient
of $S^k f$ in the induction step reduces, for $Z=\rho wt^2$, to
\[
 C(h,k)(1-Zq^{k+h+1})+q^{h+1-k}C(h,k-1)(1-Zq^k)
 =C(h+1,k)(1-Zq^{h+1}),
\]
the two Gaussian Pascal recurrences.

In \eqref{eq:iterated} take $\rho=rq$, $h=g$ and $k+\ell=g$. The
products split at $k$ because
\begin{align*}
 \eta^{-1} S^k\big(\eta(rq^2t,rqy;q)_g\big)
 &=(qt,q^2y;q)_k(Lqt,Ly;Q)_\ell,\\
 \frac{E_{Lq}}{(r qwt^2q^k;q)_{g+1}}
 &=\frac{1}{(q\zeta;Q)_\ell(q^3\zeta;q)_k}.
\end{align*}
The first equality follows by cancelling $(Lq^2t,Lqy;q)_k$
against the shifted product. Using
$C_Q(g,k)=q^{-k\ell}C(g,k)$ for the Gaussian binomial in base $Q$,
we obtain
\[
 U=\frac{(Q;Q)_g}{(L;Q)_g}[\xi^g]\mathcal A(\xi)\mathcal B(\xi),
\]
where $L$ is fixed during extraction and
\begin{align*}
 \mathcal A(\xi)&=\sum_{\ell\ge0}
 \frac{(Lqt,Ly;Q)_\ell\,\xi^\ell}{(Q,q\zeta;Q)_\ell},&
 \mathcal B(\xi)&=\sum_{k\ge0}
 \frac{(-1)^k Q^{\binom k2}(qt,q^2y;q)_k\,\xi^k}
 {(Q;Q)_k(q^3\zeta;q)_k}.
\end{align*}

To isolate the powers of $y$, use for $\nu=q,Q$ and $C_q=C$ the identity
\begin{equation}\label{eq:finite-pascal}
 \frac{(A;\nu)_m}{(Ad;\nu)_m}
 =\sum_{i=0}^m C_\nu(m,i)(-A)^i \nu^{\binom i2}
                   \frac{(d;\nu)_i}{(Ad;\nu)_i}.
\end{equation}
Both sides start at one and satisfy
$T_{m+1}(d)=T_m(d)-A \nu^m(1-d)T_m(\nu d)/(1-Ad)$, by Pascal's
identity on the right. Write
$\Phi(A;\xi)=\sum_{h\ge0}(A;Q)_h\xi^h/(Q;Q)_h$. Its constant
term is one and
$(1-\xi)\Phi(A;\xi)=(1-A\xi)\Phi(A;Q\xi)$, so the following
identities are formal. In particular
$\Phi(A;\xi)\Phi(B;A\xi)=\Phi(AB;\xi)$, since the product has
the same functional equation and constant term as the right side.

Apply \eqref{eq:finite-pascal} with $(A,d,\nu)=(Ly,qt,Q)$ in
$\mathcal A$ and $(q^2y,qLt,q)$ in $\mathcal B$. Summing first
over $\ell-i$ and $k-j$, respectively, gives
\begin{align*}
 \mathcal A(\xi)&=\Phi(Lqt;\xi)
 \sum_{i\ge0}\frac{(qt,Lqt;Q)_i(-Ly\xi)^iQ^{\binom i2}}
                        {(Q,q\zeta,Lqt\xi;Q)_i},\\
 \mathcal B(\xi)&=\Phi(Q/t;qt\xi)
 \sum_{j\ge0}\frac{(qt,Lqt;q)_j(-q^3y\xi)^j q^{\binom j2}}
                        {(q,q^3\zeta,q^2t\xi;q)_j}.
\end{align*}
For the latter use $(-1)^k Q^{\binom k2}(qt;q)_k=(qt)^k(Q/t;Q)_k$
and $C(k,j)=q^{j(k-j)}C_Q(k,j)$. The sum over $k-j$ yields
$\Phi(Q^{j+1}/t;q^{j+1}t\xi)=\Phi(Q/t;qt\xi)/(q^2t\xi;q)_j$.
The prefactors and the two $\xi$-dependent denominators combine as
\[
 \frac{\Phi(Lqt;\xi)\Phi(Q/t;qt\xi)}{(Lqt\xi;Q)_i(q^2t\xi;q)_j}
 =\Phi(LQ^{i+j};q^{j+1}t\xi),
\]
by the same functional equation. Thus $i=j=0$ produces the term
$(qt)^g$ subtracted in \eqref{eq:both}. For $1\le n=i+j\le g$ the
coefficient from the last $\Phi$, including the prefactor of $U$, is
\[
 \frac{C_Q(g,n)(Q;Q)_n}{(L;Q)_n}(q^{j+1}t)^{g-n}.
\]

For $n=1$ the two contributions to $\eta U$ sum to
\begin{equation}\label{eq:linear}
 C(g,1)t^{g-1}y\frac{c(t)c(qt)}{1-L}
       \left(-\frac{1}{e_1}+\frac{q}{r e_3}\right).
\end{equation}
For $n\ge2$ put $\alpha=Q^i$ and $\beta=q^j$. The contribution
of $(i,j)$ to $\eta U$ is
\begin{align}
 &\mathcal C_{ij}\,e_2(\alpha-\beta)(q\alpha-\beta),\label{eq:match}\\
 &\mathcal C_{ij}=
 \frac{C(g,n)t^{g-n}y^n r^{i-1}(q;q)_{n-2}c(t)c(qt)q^{n-1}}
 {(L;Q)_n(Q;Q)_i(q;q)_j}
 \frac{\prod_{\ell=2-i}^j f_\ell}{\prod_{\ell=2-i}^{j+2}e_\ell} .
 \notag
\end{align}
Indeed the two numerator products in the sums give
$f_1\prod_{\ell=2-i}^j f_\ell$, with $\eta Lf_1=c(t)c(qt)$, and
the two $\zeta$-products give $\prod_{\ell=2-i}^{j+2}e_\ell/e_2$.
For the scalars use
\begin{align*}
 C_Q(g,n)q^{(j+1)(g-n)}L^i&=C(g,n)r^{i-1}Lq^{(i-1)n},\\
 \frac{(-1)^n q^{(i-1)n-\binom i2+3j+\binom j2}(Q;Q)_n}{(q;q)_{n-2}}
 &=q^{j-i}(1-q^{n-1})(1-q^n)
 =q^{n-1}(\alpha-\beta)(q\alpha-\beta).
\end{align*}

\subsection{Matching the partial fractions}
We compare \eqref{eq:linear} and \eqref{eq:match} with
$(rwq/L^2)\mathcal D H$. For $n=1$, substitution in
\eqref{eq:three-shifts} gives \eqref{eq:linear} using
$q^g=L/r$ and $e_3+qe_1=(1+q)e_2$.

For $n\ge2$ partial fractions in $h$ give
\begin{equation}\label{eq:poles-partial}
 [h^a]\frac{(th,Lth;q)_{n-1}}{(h,\zeta h;q)_{n-1}}
 \equiv\sum_{k=0}^{n-2}\frac{r^k}{(Q;Q)_k(q;q)_{n-2-k}}
 \prod_{\ell=-k}^{n-2-k}\frac{f_\ell}{e_\ell}
 \pmod{t^{2a}} .
\end{equation}
The polynomial part is constant. Removing $1-hq^k$ and evaluating
at $h=q^{-k}$ gives the displayed terms. At the other poles
$h=(\zeta q^k)^{-1}$ the numerator has a pole in $t$ of order at most
$2(n-1)$, offset by the zero of $1/(h;q)_{n-1}$. Coefficient
extraction then supplies $(\zeta q^k)^a$. The extra $t^g$ in $H$ puts
these terms beyond degree $b$ even after the shifts.

Insert \eqref{eq:poles-partial} in \eqref{eq:three-shifts}.
For the shift $t\mapsto q^s t$, $s=0,1,2$, set
$i=k+2-s$ and $j=n-i$. The numerator product now runs from
$2-i$ to $j$ and the denominator from $2-i+s$ to $j+s$.
The factor $1-\zeta$ becomes $e_{2s}$. Use
\[
 r^{k+1}q^{gs}=r^{i-1}L^s,\qquad
 w^nt^g=q^n y^n t^{g-n},\qquad
 \frac1{C(b-2,n-2)}=\frac{(q;q)_{n-2}}{(LQ^2;Q)_{n-2}}.
\]
After division by $\mathcal C_{ij}$, the three shifts give
\begin{align*}
 &\frac{(1-\alpha)(1-q\alpha)(1-q\zeta\beta)(1-q^2\zeta\beta)}{e_1}\\
 &\quad-\frac{(q+1)e_2(1-\alpha)(1-\beta)
                  (1-q^2\zeta\alpha)(1-q^2\zeta\beta)}{e_1e_3}\\
 &\quad+\frac{(q-\beta)(1-\beta)(1-q^2\zeta\alpha)(1-q^3\zeta\alpha)}{e_3}.
\end{align*}
For example, the middle factorial ratio is $(1-\alpha)(1-\beta)$
and its missing factors are $e_{2-i}e_{j+2}$. The factorial ratios
vanish whenever $k$ lies outside $[0,n-2]$.
This quadratic in $\beta$ equals $e_2(\alpha-\beta)(q\alpha-\beta)$.
Indeed at $\beta=1,q,(q^2\zeta)^{-1}$ it gives, respectively,
\[
 e_2(1-\alpha)(1-q\alpha),\qquad
 qe_2(1-\alpha)(q-\alpha),\qquad
 \frac{e_2(1-q^2\zeta\alpha)(1-q^3\zeta\alpha)}{q^4\zeta^2}.
\]
These three distinct values of the argument suffice. Thus the partial
fractions reproduce \eqref{eq:match} for each pair, proving \eqref{eq:kernel} on
applying $\langle\,\cdot\,\rangle_b$.

\subsection{The third term at its first transverse degree}
Let $g\ge3$, $J=3$ and $3\le X\le a-2$. Set $k=X-3$,
$d=a-2-k$ and $M=b-2$. The centered coefficient of $s_{(X,3)}$
from the third summand alone is
\begin{equation}\label{eq:third}
 G(g,3)\left(\frac{[X]}{[M]}G(M,k)G(M-1+d,d)
                +G(M-1,k)G(M-2+d,d-1)\right).
\end{equation}

Indeed after removing $w^3$ we need only $u^kv^0$. Thus $\zeta$ vanishes,
and the second symmetric alphabet contributes one. The exterior
factor gives
\[
 [u^kv^0]\prod_{j=1}^M N(tq^j)
 = t^k q^{k(k+1)/2} C(M,k).
\]
Hence, before centering, multiply the $t^d$ coefficient below by
$rC(g,3)q^{k(k+1)/2}C(M,k)/C(M,1)$. By \eqref{eq:poles-partial}
the remaining product is
\[
 \frac1{1-q}\left(\frac{1-qLt}{(q^2t;q)_M}
                 -qr\frac{1-t/q}{(qt;q)_M}\right).
\]
Its coefficient at $t^d$ is
\[
 \frac{q^{2d}}{1-q}\left((1-q^X)C(M-1+d,d)
       +q^{k+1}(1-q^{M-k})C(M-2+d,d-1)\right).
\]
Both terms are centered at exponent $(bd+a)/2$, cancelled by the
outer scalar and the exterior factors after normalization. Now
$[M-k]G(M,k)=[M]G(M-1,k)$ gives \eqref{eq:third}.
The first term including $G(g,3)$ is Laurent by subtraction, as in
Section~\ref{sec:poles}. The argument of Lemma~\ref{lem:first-integral}
therefore gives nonnegative weights here too.

\begin{proposition}\label{prop:congruence}
Let $b>a\ge2$, $g=b-a\equiv0,1\pmod a$, and
$\lambda=(p,s,2^J,1^{X-J})\vdash ab$. Then $c_{a,b}(\lambda)\ge0$
for $J\le2$. Under the same congruence assumption, for
$J=3$, $g\ge3$ and $3\le X\le a-2$, put
$d=a+1-X$. The inequality holds if $X=4$, if $X=6$, or if
$d\mid X$ and $p-s\ge X-d-1$.
\end{proposition}
At $g=1$ the full comparison for these tails is in \cite{Adjacent}.

\begin{proof}
The two terms of \eqref{eq:twofirst} are genuine. Indeed one of $[g]$ and $[b-1]$
is $[ca]$ for a positive integer $c$. The quotient $[ca]/[a]$ is
a sum of opposite monomial pairs $x^m+x^{-m}$ with
$0<m\le(c-1)a$, and possibly $1$. The other dimension $j$ exceeds
$(c-1)a$, so each pair gives $[j+m]+[j-m]$. This proves the
Foulkes inequality whenever $J\le2$.

When $J=3$ we must also consider \eqref{eq:third}.
For $X=4$ we have $G(M,1)=[M]$. For $X=6$ the first quotient with
$G(M,3)$ is $(x^3+x^{-3})G(M-1,2)$.
By Clebsch--Gordan, $\bigwedge^2[M-1]$ has strings of dimensions
$2M-5,2M-9,\ldots$ down to $1$ or $3$. The only possible loss
is $-[2]$ from $[1]$, cancelled by $[5]$ whenever $[1]$ occurs.
Finally
\[
 \frac{[X]}{[M]}G(M-1+d,d)=\frac{[X]}{[d]}G(M-1+d,d-1).
\]
When $d\mid X$, the opposite pairs in $[X]/[d]$ have exponent at
most $X-d$. Any negative string has dimension strictly smaller
than this bound, while the dimension tested is $p-s+1\ge X-d$.
\end{proof}

\section{The linear term in a third letter}\label{sec:third}

We record a related calculation at $b=a+1$. It concerns the first
shapes that escape the two-letter specialization. We need only
the coefficient of one new letter. The calculations do not enter
Theorem~\ref{main}. The progressions at the end are recorded
separately with their verification status.

\subsection{The correction to the two-letter formula}
Let $b=a+1$, $a\ge3$, $\lambda=(p,s,\gamma)\vdash ab$ and $\gamma'=(i,j,1)$ with $i\ge j\ge1$.
In this appendix put
\[
 U=[2],\quad A=[a+2],\quad B=[a+1],\quad C=[a],\quad H=[a-1],
 \qquad m=a-2.
\]
Write $M=\Sym_z((1+w)A)\bigwedge_z(eH)$ and $P=(1-wz^2)M$.
The two-letter comparison is $wP_m$ by \eqref{eq:twofirst},
as in \cite{Adjacent}. The coefficient for $\gamma'$ is the
$s_{(i,j)}$ coefficient in $wR$, where
\begin{equation}\label{eq:adj-linear}
\begin{aligned}
 R={}&([2a]+e)\frac U H P_{m-1}-U M_m
       +\big((1+w)B+eC\big)M_{m-1}\\
    &+\big(e(1+w)-w([2a+2]-[2a])\big)M_{m-2}
      -w\big((1+w)H+eA\big)M_{m-3}.
\end{aligned}
\end{equation}
As before, take the multiplicity of $[p-s+1]$ only at dominant labels.

To verify \eqref{eq:adj-linear}, let $K=N(1)$, $I=N(1/q)$,
$r=q^a$, $L=qr$, $c=wr$ and $d=w/q$. Adding a transverse
letter $v'$ multiplies $F_j$ modulo $(v')^2$ by
$1+v't(K-q^jI)/(1-q)$. Indeed only the first Adams operation
contributes a linear term, obtained by summing three geometric
series. The extra factors in the extraction are
\[
 \frac{(1-v'/u)(1-v'/v)}{(1+v')(1+v'/q)}
 =1-(1+q^{-1}+e/w)v'+O((v')^2).
\]
The numerator is needed to straighten the third row. Omitting it
would count a different coefficient. The apparent pole in $e/w$
cancels against the factor $w$ in the two-letter term $wP_m$.

Here are details of the polynomial check. With $B_{a-1}(t)$ as
in Section~\ref{sec:poles}, the contribution before straightening
is $[t^{a+1}] B_{a-1}(t)\Phi/((1-q)KI)$, where
\[
 \Phi=tN(t)(1-dt)(1-ct)
 \big((K-rI)(1-Lt)(1-drt)-t(K-LI)N(rt)\big).
\]
Use the shift following Proposition~\ref{prop:gap}, now with
$Y_0=N(rt)(1-t)(1-dt)$ and $U_0=LN(t)(1-Lt)(1-ct)$.
Starting with $Q=\Phi$, subtract
$W_i[t^j]Q/([t^j]W_i)$, $W_i=t^i(q^iY_0-U_0)$,
for $(i,j)=(1,1),(2,2),(4,8),(3,7)$ in order.
The pivots are $q^i-L$ in the first two steps and
$w^2r^2(q^i-q^3r)/q$ in the last two. These operations
preserve the coefficient after multiplication by $B_{a-1}$.
Only degrees three through six remain. In
\[
 \frac{Q}{ct^3(1-q)KI}-(1+q^{-1}+e/w)(1-ct^2)
\]
replace $e,w,t$ by $xe,x^2w,z/x^{a+1}$ and multiply by $x$
for the new letter. Put $D_0=U([2a]+e)/H$. Collecting the four powers of $z$ gives
\[
 -U,\quad (1+w)B+eC+D_0,\quad e(1+w)-w([2a+2]-[2a]),
 \quad -w((1+w)H+eA+D_0).
\]
Multiplication by $M$ and extraction in degree $m$ give \eqref{eq:adj-linear}.

\subsection{The first three tails}
For $\gamma=(3),(3,1),(3,2)$ respectively the characters to be
tested are
\begin{align*}
 &[a-3]h_{a-1}[a],\qquad [a][a+2]h_{a-4}[a+2],\\
 &[a]h_2[a+1]h_{a-4}[a+1]-[2a]h_{a-3}[a+1].
\end{align*}
For the first two take the constant and linear terms of $R$.
For the third take its determinant coefficient. To detail the
simplification put $H_j=h_{m-j}[a+2]$, $K_2=h_2[a-1]$.
The determinant coefficients of $M_d$ and $eM_d$ are
$A h_{d-1}[a+2]+K_2 h_{d-2}[a+2]$ and $H h_{d-1}[a+2]$.
Thus the third expression before simplification is
\[
 \begin{aligned}
 -[a+3]H_1
 &+\big(U+BA-[2a+2]+[2a]+[2a]UA/H\big)H_2\\
 &+\big(BK_2+[2a]U(K_2-1)/H\big)H_3 .
 \end{aligned}
\]
For $a\ge4$ substitute $K_2=HC/U$,
$H_1/H_2=[2a-2]/[a-3]$ and $H_3/H_2=[a-4]/[2a-3]$.
Expansion of the brackets gives the displayed difference, using
$h_{a-3}[a+1]/H_2=B/[a-3]$ and
$h_{a-4}[a+1]/H_2=B/[2a-3]$.
To see its sign, polarize one factor of $h_{a-3}[a+1]$ and use
$[2a][a+1]\preceq[a]h_2[a+1]$. Indeed $[a][2a+1]$ covers all
but $[a]$ on the left. The missing string lies in $[a][2a-3]$.
Both factors $[2a+1],[2a-3]$ occur in $h_2[a+1]$. At $a=3$
the third expression is $-[6]$, which would require $s=1$,
outside the dominant range.

\subsection{A three followed by ones}
At $\gamma=(3,1^h)$, $a\ge4$, $0\le h\le a-2$, put $n=a-2-h$.
The character to test is
\begin{equation}\label{eq:three-hook}
 \frac{G(a,h)}{[a-1]}
 \left([a][a-3]G(a+n,n)-[2][h]G(a+n,n-1)\right).
\end{equation}
Indeed after removing $w$ in \eqref{eq:adj-linear} take $v=0$ and
extract $u^h$. With $C_i=G(a-1,i)$, $L_j=G(a+1+j,j)$ this gives
\[
 C_h\left(\frac{[2a][2]}{[a-1]}+[a+1]\right)L_{n-1}
 -C_h[2]L_n
 +C_{h-1}\left(\frac{[2]}{[a-1]}+[a]\right)L_n
 +C_{h-1}L_{n-1}.
\]
Divide by $G(a,h)G(a+n,n)$. The $C$ ratios are $[a-h]/[a]$
and $[h]/[a]$, the $L$ ratios $[n]/[a+1]$ and
$[a+n+1]/[a+1]$. Substituting the bracket formula and using
$[a-h][h+2]=[a][2]+[h][n]$ gives \eqref{eq:three-hook}.
The largest possible exponent gives zero difference for
$s<a+\binom h2$.

At $h=a-2$ the height is $a+1$ and the source vanishes.
For $h\ge2$ and $n\ge1$ the same character factors as
\begin{equation}\label{eq:hooksplit}
 V'\left(U'\Sym^n B_a-[2]\Sym^{n-1}B_{a+1}\right),\qquad
 U'=\frac{[a][a-3]}{[h]},\quad
 V'=\frac{[a]}{[h-1]}G(a-2,h-2).
\end{equation}
Here $B_j=\Sym^j\C^2$ as in Section~\ref{sec:finite}.
Suppose $a\ge3h+3$ and either $h\mid a-3$ or $h\ge4$ and
$h\mid a$. If $V'$ is genuine, so is \eqref{eq:hooksplit}.
To prove this, expand the divisible factor of $U'$ in weights
spaced $2h$ apart and pair opposite weights. The resulting dimensions
are $2a-3-h,2a-3-3h,\ldots$, ending at $h+3$ or $h-3$ respectively.
By Hermite reciprocity and polarization,
\[
 [2]\Sym^{n-1} B_{a+1}\preceq (B_n+B_{n-2})\Sym^{n-1} B_a .
\]
Identify polynomial coefficients by self-duality and apply transvectants of orders $1,h$ respectively with the variable
form $F\in B_a$. The outputs use the two largest strings just listed
and have degree $n$ in $F$. For order $j$ on $B_d$, the map at
$F=X^a+Y^a$ is, up to scale,
\[
 X^{a-j}\partial_Y^j+(-1)^jY^{a-j}\partial_X^j .
\]
This follows by expanding the $j$th power of the alternating
bidifferential operator and identifying the two arguments.
If $2j-1\le d<a-j$ the two supports are disjoint and the two
derivatives have no common kernel. Hence the map has full column
rank over the fraction field and is injective on polynomial
coefficients. The inequalities hold for both choices here.

For $h=2$ this proves the comparison at odd $a\ge9$. At even
$a\ge10$ the final quotient in grouping adjacent pairs of
$[a][a-3]$ is $[4]/[2]=[3]-[1]$. This becomes genuine after
multiplication by $V'=[a]$ and does not use either reserved string.
For $5\le a\le8$, expand the first product of \eqref{eq:hooksplit}
in ascending powers of $q=x^2$, dividing by $1+q$ by successive
subtraction. Align the centres, subtract the second product and
take first differences through the midpoint. The respective
numbers of entries are $7,12,18,25$, each with minimum one.
For $a<5$ the source vanishes by height.

\topic{An initial interval}
For $a\ge4$ and $0\le h\le a-2$ the comparison holds for
$s\le3a-5+\binom h2$. We can take $h,n\ge1$ by the previous
formulas and the height restriction. Set $z=s-a-\binom h2$.
In the uncentered notation of Section~\ref{sec:poles} let
\[
 F=C(a,h)C(a+n,n),\quad L=C(a-1,h-1)C(a+n,n-1),\quad
 F'=C(a,h)C(a+n-2,n).
\]
Here $C(\cdot,\cdot)$ denotes a Gaussian binomial.
Taking first differences in \eqref{eq:three-hook} gives
\[
 [q^z]\frac{1-q^a}{1-q^{a-1}}
       \big((1-q^{a-3})F-q^{a-1}(1-q^2)L\big).
\]
Through degree $2a-5$ the prefactor is $1+q^{a-1}(1-q)$.
Its correction is nonnegative since it uses first differences of
$F$ through $a-4$ only. For $z<a-1$ use unimodality and symmetry
of $F$, both consequences of the character interpretation.
For $z=a-1+t$, $0\le t\le a-4$, we have
$F_{t+2}=F'_{t+2}\le F'_z$ since
$t+2+z\le3a-7\le h(a-h)+n(a-2)=\deg F'$.
The second inequality follows by concavity in $h$.
For each pair counted by $L_t$ append a first row of length $a-1$
to the second diagram. The old rows have length at most $t$.
This injects the pairs into those counted by $F_z$ but excluded
from $F'_z$. Hence $F_z\ge F_{t+2}+L_t$, as required.

At $h=3$ and $6\mid a$ the factor $V'=[a][a-2]/[2]$ is genuine
by grouping consecutive pairs of strings in $[a][a-2]$.
Thus \eqref{eq:hooksplit} gives every $s$ for $a\ge12$.
For $a=6$ the expression in parentheses is $[6][7]-[2]$,
again genuine.

\subsection{Further sign tests}\label{sec:tests}
We record the following additional calculations as preliminary.
The checks still needed concern the residue calculation and exceptional
multiplier for $h=4$, the rounded endpoint bounds for $h=5$ and
the uniform remainder through the middle for fixed $h\ge6$. They give no
claim of priority for the underlying hook comparisons. The estimates
in this subsection are independent of the main theorem.

For $h=4$, $a\ge15$ and $a\equiv0,3,8,11\pmod{12}$,
$V'=[a][a-2][a-3]/([2][3])$ is Laurent by divisibility of the
indices. Write $P(t)=[q^t]((1-q^2)(1-q^3))^{-1}$, zero for $t<0$.
The first differences of $V'$ through the middle are nonnegative
below $a-3$. At $a-3+t$ they are
\[
 P(a-3+t)-P(t)-P(t-1)-P(t-3),
 \qquad 0\le t\le\lfloor(a-5)/2\rfloor .
\]
No pair of numerator indices contributes this early. For
$a=12m+c$, applying $P(s+6)=P(s)+1$ for $s\ge0$ with initial
values $1,0,1,1,1,1$ gives
\[
\begin{array}{c|l|c}
c&\text{difference}&\text{last }t\\ \hline
0&2m-P(t)-P(t-1)&6m-3\\
3&2m-P(t-1)-P(t-3)&6m-1\\
8&2m+1-P(t)-P(t-3)&6m+1\\
11&2m+1+\mathbf1_{t\equiv1\bmod3}-P(t-1)-P(t-3)&6m+3
\end{array}
\]
Checking the last value in each residue class of $t$ modulo six
suffices. Only the last entry at $c=11$ is negative, with the
last three values $1,1,-1$. Then $V'=V_0+[3]-[1]$ with $V_0$
genuine. For the remaining multiplier $[3]-[1]=x^2+x^{-2}$,
the negative factor $[2]$ becomes $[4]$. The top two strings of
$U'$ give dimensions $2a-5,2a-9,2a-13,2a-17$. All other strings
stay genuine since the smallest initial dimension is seven.
After polarization the four input degrees are $a-4,a-6,a-8,a-10$.
Orders $1,2,3,4$ give the stated outputs. All four injectivity
tests hold since $a\ge15$ and $c=11$ force $a\ge23$.

For $h=5$ and even $a=2R\ge18$ one has
$V'=[a][a-2][a-3][a-4]/([2][3][4])$.
The numerator includes a multiple of three and two even indices,
one divisible by four, so the quotient is Laurent.
Write $F(j)$ for the number of partitions into parts $1,2,3$,
zero for $j<0$. The coefficient at $2u+\epsilon$ of
$\prod_{j=2}^4(1-q^j)^{-1}$ equals $F(u-\epsilon)$ for
$\epsilon=0,1$, by prescribing the parity of the number of threes.
From $a-4$ to the midpoint $2a-10$ the even and odd first
differences are respectively
\[
\begin{array}{ll}
 F(u)-2F(u-R)-F(u-R+1)-F(u-R+2),& R-2\le u\le2R-5,\\
 F(u-1)-\sum_{j=-1}^2F(u-R+j),& R-2\le u\le2R-6.
\end{array}
\]
Earlier differences are nonnegative. For $j\ge-3$, $F(j)$ is the
nearest integer to $(j+3)^2/12$, by summing
$\lfloor(j-3r)/2\rfloor+1$ over $0\le3r\le j$ and checking the
three negative cases. Before rounding, both differences are concave
in $u$. Their endpoint values multiplied by twelve are
$(R^2+2R-14,2R-5)$ and $(R^2-14,4R-14)$.
Rounding errors lie in $[-1/3,1/4]$. Each difference is therefore
at least $13/12-1/3-4/4>-1$ and hence nonnegative.
This proves the required multiplier test for $a\equiv0,8\pmod{10}$.

\topic{A fixed number of ones}
The following asymptotic sign test is also preliminary. It uses
the uniform first-difference estimate proved below and the
divisibility test for the other multiplier.
Fix $h\ge6$. For all sufficiently large $a$ with
$\gcd(a-1,h-1)=1$, the multiplier $V'$ is genuine. Hence the
comparison holds if, in addition, $h$ divides $a$ or $a-3$.

Put $k=h-1$. In $V'=[a]G(a-1,k)/[a-1]$ the Gaussian cancels
every possible pole. Indeed for $d>1$ dividing $a-1$, the numerator
indices $a-k,\ldots,a-1$ contain one more multiple of $d$ than
$1,\ldots,k$, since $d\nmid k$. Put
\[
 \mathcal A=\{a,a-2,a-3,\ldots,a-k\},\qquad
 \bar u=k^{-1}\sum_{i\in\mathcal A}i,\qquad \sigma=\tfrac12\sum_{j=2}^k j .
\]
The uncentered polynomial has degree $D=k\bar u-2\sigma-1$. Its first
differences are the coefficients of
$\prod_{i\in\mathcal A}(1-q^i)/\prod_{j=2}^k(1-q^j)$.
Below $a-k$ these are nonnegative.

Write $t_+=\max(t,0)$. Partial fractions give, for integral $t$,
\[
 [q^t]\prod_{j=2}^k(1-q^j)^{-1}
 =\frac{(t+\sigma)_+^{k-2}}{k!(k-2)!}+O_k((1+|t|)^{k-4}).
\]
At one the two leading terms are
$(1-q)^{1-k}(1+(\sigma-(k-1)/2)(1-q))/k!$.
All other poles have order at most $\lfloor k/2\rfloor\le k-3$.

Let $f_j$ denote the density of a sum of $j$ independent uniform
variables on $[0,1]$. For $a-k\le z\le D/2$ the first difference is
\[
 \frac{\bar u^{k-2}}{k!}f_k'\big((z+\sigma)/\bar u\big)+O_k(a^{k-4}).
\]
Indeed expand the numerator over subsets $S$ of $\mathcal A$.
Replacing $\sum_{i\in S}i$ by $|S|\bar u$ changes each shift by $O_k(1)$.
The linear Taylor terms sum to zero at each cardinality, and since $k-2\ge3$,
the truncated power has a continuous second derivative of order $O_k(a^{k-4})$ here.
The resulting sum is the displayed derivative by inclusion-exclusion
for the volume of $\{u\in[0,1]^k:\sum u_i\le t\}$.

On $[1/2,k/2]$ we have $f_k'(t)\ge c_k(k/2-t)$ for some $c_k>0$.
Indeed $f_j'(t)=f_{j-1}(t)-f_{j-1}(t-1)$ for $j\ge3$.
Symmetry and induction from the triangular density give strict
positivity on $(0,j/2)$ and
$f_k''(k/2)=-2f_{k-1}'(k/2-1)<0$.
For large $a$ the argument $(z+\sigma)/\bar u$ lies between $1/2$ and
$k/2-1/(2\bar u)$. The main term is thus at least
$c_k\bar u^{k-3}/(2k!)$, which dominates the error.

\end{document}